\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.06in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,xcolor,fancyhdr,enumitem,booktabs}
\definecolor{ink}{HTML}{182D42}
\definecolor{link}{HTML}{146765}
\usepackage[colorlinks,linkcolor=link,citecolor=link,urlcolor=link,pdfauthor={Tom Light},pdftitle={Relative derived Satake for split GL(n)}]{hyperref}
\setlist{nosep,leftmargin=1.7em,topsep=4pt}
\allowdisplaybreaks[1]\emergencystretch=1.2em
\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{criterion}[theorem]{Criterion}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}\newcommand{\Z}{\mathbb Z}
\newcommand{\G}{\widehat G}\newcommand{\g}{\widehat{\mathfrak g}}
\newcommand{\A}{\mathbb A}\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}\newcommand{\Gr}{\mathrm{Gr}}

\newcommand{\D}{\mathcal D}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\rk}{\operatorname{rk}}\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Hom}{\operatorname{Hom}}\newcommand{\End}{\operatorname{End}}
\newcommand{\im}{\operatorname{im}}\newcommand{\gr}{\operatorname{gr}}
\newcommand{\Perf}{\operatorname{Perf}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\SO}{\mathrm{SO}}\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\U}{\mathrm U}\newcommand{\h}{\hbar}

\newcommand{\bfone}{\mathbf 1}
\newcommand{\Rep}{\operatorname{Rep}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\newcommand{\subhead}[1]{\par\smallskip\noindent{\bfseries\color{ink}#1.}\enspace}
\numberwithin{equation}{section}
\begin{document}
\thispagestyle{plain}
\begingroup\centering
{\Large\bfseries\color{ink}Relative derived Satake for split $\mathrm{GL}_n$\par}

\vspace{6pt}{\large Tom Light\par}\vspace{3pt}{\small 3 January 2027\par}
\endgroup
\medskip

\noindent\textbf{Abstract.}
We propose a proof of Chen's two relative derived Satake conjectures for split $\GL_n$ in every rank. In each block we construct a clean generator and compute its equivariant extension ranks by counting fixed flags. The main step is to realize the coordinate functions of a homogeneous space as the entries of a projection. Their commutativity reduces to a calculation on one constituent of multiplicity two. With loop rotation, the normal line in the same correspondence determines a quantum moment map. A weight argument treats composition, convolution and the module action together. We then identify the resulting algebra with the Rees algebra of differential operators on the homogeneous space and rule out a character twist.

\subhead{Authorship and verification}
This preprint presents a candidate proof. Tom Light directed the project.
Under human guidance, AI tools including OpenAI's ChatGPT generated most of the text and contributed to the derivations, literature searches, computational tests and proof revisions. Human verification covers part of the argument. The full proof awaits independent verification. Section~\ref{sec:audit} gives a guide to the proof and the scope of the computational checks.

\section{The equivalences and the proof strategy}\label{sec:target}
The ordinary Satake correspondence turns modifications of lattices into representations of the dual group. A relative version asks how these modifications act on lattices equipped with a form. Already for a split general linear group, several different signatures occur on the spectral side. The task is to separate their contributions and to identify the higher extension groups, their multiplication and the action on them. We do this first on a set of generators. Loop rotation keeps track of the operators that survive in the quantized problem.

We work over $\C$ and use rational models of constructible complexes before extending scalars. Write $O=\C[[t]]$, $F=\C((t))$, $G=\GL_n$, $K_0=G(O)$, $\G=\GL_n(\C)$ and $\g=\operatorname{Lie}\G$. Put $H^*=H(-t)^{\mathsf T}$. Take $J$ anti-diagonal with alternating entries $1,-1,\ldots$ and define
\[
 \theta_0(g)=Jg^{-\mathsf T}J^{-1},\quad
 \theta(g)(t)=\theta_0(g(-t)),\quad
 Y=\{\gamma\in G(F)\mid \gamma\theta(\gamma)=1\}.
\]
Write $R_{\rm rot}=\widetilde{\mathbb G}_m$ for double rotation, acting by $t\mapsto z^2t$. The categories $\D_c$ use the constructible convention of \cite[\S2.3]{C}. For nonnegative $p+q=n$ put
\[
 K_{p,q}=\GL_p\times\GL_q,\qquad X_{p,q}=\G/K_{p,q},\qquad
 \mathfrak p_{p,q}=\left\{\begin{pmatrix}0&A\\B&0\end{pmatrix}\right\}\subset\g,
\]
where the positive space has dimension $p$. Use the trace pairing. A factor of rank zero is trivial. Write $D_\h(X)$ for the algebra of global differential operators with its order filtration in Rees form. Both $\h$ and infinitesimal operators have degree two. All displayed algebras on the spectral side have zero differential.
\newpage
\begin{theorem}[Split $\GL_n$ case of {\cite[Conjectures 2.7 and 2.8]{C}}]\label{thm:goal}
For every $n\ge1$ there are equivalences of idempotent-complete stable categories compatible with the respective derived Satake actions.
\begin{align}
 \D_c(K_0\backslash Y)&\simeq
 \bigoplus_{p+q=n}\Perf\big(\mathfrak p_{p,q}^{*}[2]/K_{p,q}\big),
 \label{eq:aim}\\
 \D_c((K_0\rtimes R_{\rm rot})\backslash Y)&\simeq
 \bigoplus_{p+q=n}\Perf_{\rm weak}^{\G}(D_\h(X_{p,q}))
 \simeq \bigoplus_{p+q=n}\Perf(\U_\h(\g),K_{p,q}).
 \label{eq:aimrot}
\end{align}
On the first line $[2]$ places linear functions in degree two. The action uses the cotangent moment maps. On the second line it is tensor product with asymptotic Harish-Chandra bimodules. We fix the Satake coordinates in Section~\ref{sec:moment}. A seed with parameters $(d,r)$ as in \eqref{eq:seed} gives $\{p,q\}=\{n-r,r\}$. For $d>0$ the two sign choices give equivalent summands, which we assign to $(n-r,r)$ and $(r,n-r)$ in either order.
\end{theorem}

\subhead{The connection to the real curve}
Scholze \cite[pp.~62--63]{Sch} uses the identification of the twistor sphere modulo the antipodal involution with $\mathbb{RP}^2$. A split dual local system has involutive classical monodromy. Its $\pm1$ eigenspaces give $p,q$. The cellular cochains of a representation $(U,s)$ are $U\xrightarrow{1-s}U\xrightarrow{1+s}U$, so $H^2=U^{-}$ in characteristic zero. For the adjoint representation this is precisely $\mathfrak p_{p,q}$. Chen's Koszul description \cite[Lemma 4.2]{C} explains the connection to the real curve. The present problem concerns the loop category over $\C$. The Whittaker normalization, singular support and integral real correspondence require separate work.

\subhead{Outline and relation to earlier results}
Chen \cite[Theorems 5.1, 5.2, 5.7]{C} treats a quasi-split block under group hypotheses, the other involution giving the unitary family, and split $\GL_2$. The first signatures with $0<\min(p,q)<\lfloor n/2\rfloor$ are $(3,1)$ and $(1,3)$ in rank four. Chen reports the Chen--Yi module equivalence and a more general cleanness result in \cite[Theorem 2.6 and Remark 5.2]{C}. Lemma~\ref{lem:clean} and Proposition~\ref{p:graph} below are proved without those announcements. We also avoid using the loop Matsuki equivalence announced in \cite[Theorem 4.1]{C}. The proof has three steps.
\begin{enumerate}[label=(\arabic*)]
\item Construct $n+1$ clean objects $F_i$, compute the graph of standard modifications and determine the generic multiplicities of the internal endomorphisms. This supplies orthogonality, generation and the ranks.
\item Construct a projection with commuting entries. A single multiplicity-two constituent suffices to check commutativity. The rank follows from nonvanishing exterior powers and a bound on central parameters. One extra residual modification distinguishes the projection from its complement in the unequal case.
\item Recover the quantum moment map from the normal line to the two-step exceptional divisor. Show that the full spherical action is generated by it and the ordinary tensor category. Use a common weight grading for the spherical and module categories, then reconstruct the filtered algebra, including above the discriminant.
\end{enumerate}
Only the ordinary geometric Satake tensor equivalence \cite{MV} is needed as a tensor-category input for the calculation of spherical morphisms. We give a graded model of the derived equivalence of \cite{BF} on free generators and construct its enhancement together with the relative action. The parity and semisimplicity results in \cite[Theorems 32, 36]{CY} give shortcuts for Sections~\ref{sec:graph}--\ref{sec:rank}. We give weight arguments for the required facts as well.

The constructions and pointwise purity in Section~\ref{sec:mixed} use only the finite geometry of Section~\ref{sec:clean}, the word correspondences and the cited mixed Hodge formalism. They can be read immediately after Section~\ref{sec:clean}.

Chen also credits Dougal Davis with an independent
formulation of related conjectures \cite[Remark 2.9]{C}.
Our passage from Hecke generators to perfect modules
over their internal endomorphism algebras follows the
strategy of Chen \cite[Theorem 4.8]{C0} and
\cite[proof of Theorem 5.1]{C}.
Here we work with a generator in each block and describe the
action on morphisms between free objects explicitly
in Section~\ref{sec:cat}.

\section{A finite-dimensional model for the generators}\label{sec:clean}

Put $c=0$ for even $n$ and $c=1$ for odd $n$. The substitution $H=t^c\gamma J$ identifies $Y$ with the invertible matrices satisfying $H^*=-H$. The action is $H\mapsto gHg^*$. In these coordinates double rotation is $H(t)\mapsto z^{-2c}H(z^2t)$.

\subhead{Orbits and dimensions}
Write $\lambda$ for the increasing list of elementary divisors, recording valuations, and $m_b$ for the multiplicity of $b$. Even $b$ require even $m_b$. The stabilizer has reductive quotient
\begin{equation}\label{eq:stab}
 \prod_{b\ {\rm even}}\Sp_{m_b}\ \times\
 \prod_{b\ {\rm odd}}\mathrm O_{m_b}.
\end{equation}
Indeed split off the lowest valuation block using its nonsingular residue form, alternating at an even valuation and symmetric at an odd valuation. Schur complementation removes cross terms. A correction $1+t^j B$ changes the next coefficient by the linearized congruence map, which is onto the appropriate symmetry space by division by two. Iteration gives constant blocks times $t^b$. The filtration by valuation gives the indicated quotient with block triangular unipotent kernel modulo the congruence subgroup. Write $\epsilon_b=+1$ for the trivial character and $-1$ for the determinant on each orthogonal factor.

Use the dimension function
\begin{equation}\label{eq:d}
 \delta(\lambda)=\tfrac12\sum_{a<b}m_a m_b(b-a)
             +\tfrac12\left(\sum_{b\ {\rm odd}}m_b-c\right).
\end{equation}
To check it, first shift all entries by a common even integer so that they are positive. In the space of integral skew forms the orbit has codimension
$\sum_{i<j}\min(\lambda_i,\lambda_j)+\sum_i\lfloor\lambda_i/2\rfloor$.
This follows by counting the missing coefficients in $BH+HB^*$, with odd powers only on the diagonal. The codimension is $n\sum_i\lambda_i/2-\delta(\lambda)-c/2$. A congruence with $\diag(t,1,\ldots,1)$ removes $n$ free coefficients in the ambient space and raises the determinant valuation by two. This accounts for the change of ambient dimension between components and gives the Hecke normalization. In particular a standard modification uses the shift $n-1$.

\subhead{The distinguished orbits}
Take $0\le d\le n$ with $n-d=2r$. Use the multiset
\begin{equation}\label{eq:seed}
 \lambda(d)=\{c+1-d,c+3-d,\ldots,c+d-1\}\ \sqcup\ \{c^{(2r)}\}.
\end{equation}
The first list has $d$ entries. Give its odd levels alternating determinant characters in increasing order. There is one choice for $d=0$ and two for $d>0$. If $c=1$, the character at the middle level is on the whole $\mathrm O_{2r+1}$. Let $i$ index these $n+1$ choices. Write $F_i$ for the perverse intersection complex, $H_i$ for a stabilizer and $\chi_i$ for its character. For example in rank four the lists are $(0,0,0,0)$, $(-1,0,0,1)$ and $(-3,-1,1,3)$.

The next lemma permits the use of an ordinary orbit stalk when calculating extensions. The finite comparison in its proof will also supply the Hodge calculation in Lemma~\ref{lem:words}.

For related comparisons with orthogonal and symplectic
nilpotent orbits, see \cite[\S5.3, Proposition 22 and
Remark 23]{CY} and \cite[Theorem 6.6]{LWW}. We use
a framed cokernel and its residue pairing to track
the determinant local systems at finite precision.

\begin{lemma}\label{lem:clean}
Each $F_i$ is clean. For the corresponding orbit inclusion $j$ and local system $L_i$, the map $j_! L_i[\delta]\to j_* L_i[\delta]$ is an isomorphism.
\end{lemma}
\begin{proof}
Multiply $H$ by $t^{2a}$ for $a$ large enough that all exponents are positive and the new determinant valuation is at least five. Here a positive matrix has all entries in $tO$. The positive locus is closed in the component with the specified determinant valuation $N$ and contains the closure under consideration. The vector space
\[
 W=O^n/H O^n,\qquad
 (v,w)=\operatorname{res}_{t=0} v^* H^{-1}w\,dt
\]
has dimension $N$. The two minus signs from skew symmetry and the residue cancel, so the pairing is symmetric. It is nondegenerate by the residue duality of $O$ and $F/O$. Multiplication by $t$ is a skew-adjoint nilpotent $A$ with exactly $n$ blocks of the shifted sizes.

Here are details of the local comparison. After choosing an orthonormal frame of $W$, let $u:\C^n\to W$ be the images of the standard generators. This map induces a basis modulo $AW$. The coefficient of $t^{-j-1}$ in entry $a,b$ of the inverse is $(u e_a,A^j u e_b)$ by taking a residue. The polar part of the inverse matrix is
\[
 P(t)=u^{\mathsf T}(t-A)^{-1}u.
\]
Conversely add any regular skew series $B$ to $P$. The map $O^n\to(F/O)^n$ given by $P+B$ factors as
\[
 \sum t^j v_j\longmapsto \sum A^j u v_j\longmapsto
 u^{\mathsf T}(t-A)^{-1}\sum A^j u v_j\bmod O^n .
\]
The first arrow is onto by Nakayama. The second is injective by skew adjointness and generation. The image needs $n$ generators, so all $n$ Smith factors have poles. Hence $(P+B)^{-1}$ is a positive skew matrix and recovers the framed data.

\subhead{Finite precision}
The following detail makes the smooth comparison valid at a finite level. Take $M>2N+2$ and keep the matrix $H$ modulo $t^M$. Its cokernel, pairing and polar inverse are determined by that jet since the order of a pole of $H^{-1}$ is at most $N$. Conversely put $H_0=P^{-1}$. For regular skew tails $B,C$, the difference of their inverse matrices is
\[
 (1+H_0 B)^{-1}H_0(C-B)H_0(1+C H_0)^{-1}.
\]
Thus the ambiguity in $B\bmod t^M$ is exactly the kernel of $B\mapsto H_0 B H_0\bmod t^M$. This has constant dimension $nN$. To see this, write $H_0=g D g^*$ with $D$ the constant-block normal form. After the congruence change, multiplication by $D$ on the two sides shifts an entry $i,j$ by $\lambda_i+\lambda_j$, where here the $\lambda_i$ are the positive shifted exponents. The constant block units can be removed after the multiplication. Each independent off-diagonal entry loses $\lambda_i+\lambda_j$ coefficients and each odd diagonal entry loses $\lambda_i$. The sum is $nN$. The constant rank gives a vector subbundle and the quotient is a vector bundle on the space of $(A,u)$.

All maps used here are algebraic on these reduced finite strata. For instance the universal cokernel is the cokernel of a constant-rank map on jets, and inversion is given by the adjugate and the invertible leading coefficient of the determinant. Local splittings of the constant-rank linear maps give regular inverse charts. Consequently the framed positive jet space is smooth over the $n$-block nilpotent locus, by the open condition on $u$ and this vector bundle. It is also smooth over the unframed space by the orthogonal frame torsor.

On a Jordan stratum the comparison respects the stabilizer characters. More explicitly a congruence by $g$ induces $v\mapsto gv$ on the cokernel, preserving its residue pairing. On a constant block it acts on the primitive multiplicity space by the residue isometry at that level. Hence the determinant characters on the two sides pull back to the same local systems. Both comparisons preserve IC extensions up to the common smooth shifts on each chart. The $n$-block locus is open in the orbit closure under consideration since kernel dimension can only increase under specialization.

For the connected group $\SO_N$ the generalized Springer defect is
\begin{equation}\label{eq:def}
 k=\left|\sum_{j=1}^m(-1)^{j-1}\epsilon_{b_j}\right|,
\end{equation}
where $b_1<\cdots<b_m$ are the odd parts of odd multiplicity. Indeed, in the descending order used in \cite[\S\S1.4--1.5]{W}, the formula is $\left|c+\sum_{j=1}^{m}(-1)^j(1-\epsilon_{b_{m+1-j}})\right|$. The constant terms cancel because $m\equiv c\bmod 2$. Reversing the order or changing all the signs does not affect this number. The very even partitions have defect zero. Different defects belong to orthogonal Springer summands \cite[Theorem 3.5]{RR}.

These statements can be used for the complex Betti vanishing here. Work over the algebraically closed field $\C$, take the determinant local systems over $\mathbb Q$ and compare after extension to $\overline{\mathbb Q}_\ell$. The comparison of constructible cohomology on complex varieties applies equivariantly by the simplicial presentation of the quotient, degree by degree. The orbit characters are given by finite covers, and intermediate extension commutes with comparison by its construction from the two extensions and perverse truncation. Vanishing descends to rational coefficients and then extends to $\C$.

In particular all local systems in an IC stalk have the same defect as the IC label. To see this, induct on orbit dimension, proving the stalk and costalk assertions together. For any smaller inclusion $j'$ and simple local system $L'$ the two extensions $j'_!L'$ and $j'_*L'$ lie in the defect summand of $L'$. Indeed the triangles comparing them to the smaller IC have boundary terms built, by stratification, from extensions of the still smaller stalks or costalks, to which the induction applies. The fully faithful functor $j'_*$ therefore splits the category on this orbit into orthogonal subcategories generated by the characters of each defect. Each such subcategory has cohomology sheaves of that defect, by semisimplicity of the equivariant local systems and the long exact sequence. Adjunction against $j'_*L'$ in all degrees now rules out any other summand in the restriction of the larger IC. Duality handles costalks. Restricting from $\mathrm O_N$ to $\SO_N$ suffices for this vanishing.

The defect of \eqref{eq:seed} is $d$. A boundary list of this defect would have at least $d$ distinct odd parts. Among $d$ distinct odd integers the sum of squared distances from $c+2a$ is minimized by the centered staircase in \eqref{eq:seed}, since $c\equiv d\bmod 2$. The extra $2r$ distances are nonnegative. On the other hand any strict degeneration of the Jordan type strictly decreases the sum of squares at fixed total size, by dominance. Thus no boundary stalk survives. Duality gives the costalk assertion.
\end{proof}

\section{One modification and the graph of simple objects}\label{sec:graph}

Let $V=\C^n$ be the standard representation of the dual group $\G$, with $V\star-$ the modification raising determinant valuation by two. Reversing Satake conventions exchanges $V$ with $V^*$ throughout. The following computation is also useful for testing the proposed degree-zero algebra independently of any labeling of minimal $K$-types.

\begin{prop}\label{p:graph}
For the action of $V$, the possible moves from a signed list are as follows. Every allowed output occurs once.
\begin{enumerate}[label=(\roman*)]
\item An odd entry $a$ moves to $a+2$ if $m_{a+1}=0$. It carries its sign and can merge only with the same sign.
\item Two equal entries $a$ move to two entries $a+1$. The old sign at any surviving odd level is retained. If a new odd level is created, either sign is possible.
\end{enumerate}
Here an empty level loses its sign. If only one copy of an odd level moves, the remaining copies retain the sign. The action of every Satake representation is perverse exact. The $F_i$ generate the category under the Hecke action, summands, shifts and cones.
\end{prop}
\begin{proof}
Fix an output lattice with form $H$ of type $\lambda$. To see which lattice to enlarge, write the modification as $H=gH_{\mathrm{in}}g^*$ with $L=gO^n\subset O^n$ of colength one. The input is the Gram matrix of $H$ in the basis $(g^{-1})^*$ of
\[
 L^\#=\{v\in F^n:v^*L\subset O\}=(g^{-1})^*O^n .
\]
This duality identifies the choices of $L$ with the over\-lattices of length one above $O^n$. They correspond to lines in $O^n/tO^n$ via $L^\#\mapsto tL^\#/tO^n$.

For such a line let $b$ be the smallest exponent where it has nonzero projection. Write $h_b=\sum_{a>b}m_a$ and $s=h_b+m_b$. After a change of basis, the enlargement divides a lift of the line by $t$. The strata with prescribed leading line have affine fibers of dimension $h_b$. The following table lists the input type $\mu$, the dimension $f$ of the set of lines of the given kind, and the difference of orbit dimensions.
\begin{center}\small
\begin{tabular}{@{}llll@{}}\toprule
Leading line at $b$ & Change from $\lambda$ to $\mu$ & $f$ & $\delta(\lambda)-\delta(\mu)$\\\midrule
Odd, nonisotropic & $b\mapsto b-2$ & $s-1$ & $n+1-2s-m_{b-1}$\\
Odd, isotropic & $b,b\mapsto b-1,b-1$ & $s-2$ & $n+3-2s$\\
Even & $b,b\mapsto b-1,b-1$ & $s-1$ & $n+1-2s$\\\bottomrule
\end{tabular}
\end{center}
A row with no such lines makes no contribution. For the first row split off the nondegenerate line. In the other rows pair the line with a dual vector in its leading block. After enlargement the off-diagonal leading coefficient of the plane is a unit at exponent $b-1$. The new diagonal term has valuation at least $b-1$. Eliminating the plane leaves the other elementary divisors unchanged. Terms from higher levels can also be removed before enlargement by a block triangular isometry lifting the chosen higher coordinates. For example, a lower block shear from level $b$ to $b'>b$ has adjoint correction divisible by $t^{b'-b}$ in the opposite direction, so exponentiating the skew-adjoint shear realizes the prescribed change modulo $t$. Substitution in \eqref{eq:d} gives the last column.

In every row $2f\le n-1+\delta(\mu)-\delta(\lambda)$. The slack in the first row is $m_{b-1}$ and in the other two rows it is zero. Consequently the proper convolution, with its shift $n-1$, satisfies the perverse stalk bound. The strict IC stalk bound on every smaller input stratum excludes its contribution in top degree. Verdier duality gives the costalk bound. The determinant modifications are isomorphisms with the indicated dimension convention. Since every irreducible occurs in a tensor power of $V$ times a determinant power, this proves exactness.

For the required splitting one may use \cite[Theorem 36]{CY}. There is also a direct verification for these convolutions. Lift the finite sign IC to Hodge modules as in Section~\ref{sec:mixed}. The flag projection is projective and the shifted input on its source is pure by the frame-chart argument in Lemma~\ref{lem:words}. Thus its perverse output is semisimple on the atlas by the pure direct image theorem. Forgetting equivariance is fully faithful on the perverse heart here. Indeed the acting group on the finite jet atlas is connected, so the two pullbacks of a morphism to group times atlas agree once they agree at the identity, using the equivariant identifications and the vanishing of negative perverse Hom. Hence the splitting is equivariant.

There is a possible connecting map from the boundary into the top contribution of the input orbit. Here are two checks of its vanishing. Put $j=-\delta(\lambda)$ and take the open inverse image of the input orbit in the inverse image of its closure. The table and the strict IC inequality put the remaining boundary cohomology in degrees $\le j-1$.

In the Hodge model of Section~\ref{sec:mixed}, write $w$ for the weight of the shifted input on the flag space. Restriction and compactly supported direct image give weights $\le w+j-1$ on that boundary group in degree $j-1$. On the open part in degree $j$ we have only the top compactly supported cohomology of the smooth space of lines with finite-monodromy coefficients. It is pure of weight $w+j$ by duality. The connecting map is therefore zero. Alternatively the parity theorem \cite[Theorem 32]{CY} and even codimension (also clear from the nilpotent charts) improve the boundary bound to $j-2$.

Only equality in the displayed dimension bound contributes a new simple summand at $\lambda$. On the open stratum of lines the top compactly supported cohomology is given by coinvariants of the pulled back rank-one local system on each connected component. The sign calculation can be read from the stabilizer of a line. In the first row its orthogonal part at $b$ is $\mathrm O_1\times\mathrm O_{m_b-1}$. The first factor acts on the moved line at $b-2$ and the second acts on the remaining block. The character extends across the full $\mathrm O_{m_b}$ exactly when the signs on all nonzero factors match. Equivalently, unequal signs give monodromy $-1$ on the variety of nonisotropic lines.

For an isotropic line the Levi on the plane acts by $z,z^{-1}$, so its determinant is one. The other factors are unchanged. The quadric of isotropic lines is connected except for a symmetric plane, where its two points are interchanged by the determinant component. They give both signs. These are precisely (i) and (ii). For a given input and output the changed multiplicities specify the row and level uniquely.

To prove generation use the graph with edges in both directions, which is allowed by rigidity. A pair can be moved freely up or down one level at a time. Move all pairs to an unused even level far below the singletons, retaining the signs on levels left occupied. If two consecutive remaining singletons have the same sign, bring them together by moves of size two and remove the new pair in the same way. When singletons alternate, move them without crossing to the centered staircase. Move the stored pairs to the middle, choosing the existing sign when needed. This ends at \eqref{eq:seed}. A sufficiently low even level avoids all the single moves. Bounded constructible objects are generated by the simple perverse sheaves by truncation and finite stratification.
\end{proof}

\begin{remark}\label{rem:word}
Recording one sign for every odd entry and cancelling adjacent identical signs gives an alternating word. Both moves preserve it, as does the central translation by two. This distinguishes the $n+1$ connected components of the graph. Orthogonality in higher degrees still requires a separate argument.
\end{remark}

\section{Fixed chains and the extension ranks}\label{sec:rank}

For $F_i$ of type $(d,r)$ choose a torus $S=(\C^\times)^r$ acting with opposite characters on $r$ hyperbolic planes in the middle and trivially on the residual $d$ lines. Representatives for the finite components flip the unpaired lines, including the middle line in odd rank. They commute with $S$. Put
\[
 R_i=H^*(BH_i;\C)=\C[e_1(x^2),\ldots,e_r(x^2)],\qquad
 M_i=\GL_d\times(\C^\times)^r_{\rm diag}\ \subset\ \G .
\]
Here $x^2=(x_1^2,\ldots,x_r^2)$ for coordinates on $\operatorname{Lie} S$, and $e_j$ is the elementary symmetric polynomial. The torus in $M_i$ acts by the \emph{same} scalar on the two positions of each pair. A modification on either axis changes the exponent of the pair by one. This explains why the count below constrains the sum of the two axis counts. The cohomology formula follows from \eqref{eq:stab} since the connected middle group is $\Sp_{2r}$ or $\SO_{2r+1}$. In either case the component group acts trivially on its cohomology. The even universal Chern classes restrict to $(-1)^j e_j(x^2)$.

It will be enough to work with the representations $T_k=V^{\otimes nk}\otimes\det^{-k}$, $k\ge0$. Each irreducible of trivial central character occurs in some $T_k$, by adding a large rectangle to its highest weight.

\begin{prop}\label{p:rank}
For every $i,j,k$ the module $\Ext^*(T_k\star F_j,F_i)$ is finite free over $R_i$. Its rank is
\begin{equation}\label{eq:rank}
  \rk_{R_i}\Ext^*(T_k\star F_j,F_i)
   =\begin{cases}\dim (T_k)^{M_i}&i=j,\\0&i\ne j.\end{cases}
\end{equation}
On the diagonal the Ext groups are even. The same orthogonality holds for arbitrary Satake representations if $i\ne j$.
\end{prop}
\begin{proof}
By Lemma~\ref{lem:clean} and adjunction the test is the ordinary restriction of $T_k\star F_j$ to the orbit of $F_i$, mapped into $\chi_i[\delta_i]$, where $\delta_i=\delta(\lambda(d_i))$. Let $B$ be the stalk at the chosen representative. In a Hodge lift of the word, $\mathcal H^a B$ has weight $w+a$ by the pointwise calculation in Lemma~\ref{lem:words}. This calculation does not use the present proposition.

The spectral sequence for the connected stabilizer, followed by taking component invariants, has terms
\[
 \left(H^l(BH_i^\circ)\otimes(\mathcal H^a B)^*\otimes\chi_i\right)^{\pi_0 H_i}
 \quad\text{in degree }l-a-\delta_i .
\]
Here $BH_i^\circ$ denotes the classifying stack. The weight is $l-a-w$. All differentials raise total degree by one and preserve weights, so the sequence degenerates. Its associated graded is free over $R_i$, and lifting a homogeneous basis proves freeness. The rank is the total dimension of the $\chi_i$-part of the stalk cohomology. The same degeneration for $S$ with coefficients $B$ shows that this dimension is the rank of its $\chi_i$-part over $H^*(BS)$, preserving parity up to the shift by $\delta_i$. Indeed the chosen representatives of $\pi_0 H_i$ centralize $S$ and act trivially on the base ring. One could also deduce degeneration from \cite[Theorem 32]{CY}.

\subhead{Localization}
By proper base change and the clean input, this last equivariant stalk is the cohomology with compact support of flags of $nk$ elementary modifications with the determinant translation and the given input sign system. Its rank is computed on the $S$-fixed flags. In fact the complement has a finite filtration by loci with an invertible semi-invariant of nonzero character, using ratios of Pl\"ucker coordinates on a product of finite Grassmannians. The corresponding character class kills equivariant cohomology on that locus. The restriction to fixed flags is therefore an isomorphism after localization and is equivariant for the sign representatives. The fixed flags split into weight spaces. Each step chooses an axis in one of the $r$ pairs or a modification in the residual $d$-space.

An axis pair at the input has two equal exponents. The list for $F_j$ contains at most $r_j$ disjoint equal pairs, all at level $c$. Thus $r_i>r_j$ is impossible. For $r_i<r_j$, adjunction and Verdier duality give
\[
 \Ext^a(T_k\star F_j,F_i)
 \simeq \Ext^a(F_j,T_k^\vee\star F_i)
 \simeq \Ext^a(T_k^\vee\star F_i,F_j).
\]
Indeed the generators are self-dual, and the normalized duality commutes with proper convolution. The spherical IC summands of the dual representation $T_k^\vee$ are Verdier self-dual, so the second isomorphism only requires choosing dualities on the multiplicity spaces. Each such irreducible embeds into some $T_l$, and the preceding impossibility applies with $i,j$ exchanged.

\subhead{The residual calculation}
Suppose $r_i=r_j=r$. For the $a$th pair let $u_a,v_a$ be its two axis counts. Returning to the prescribed middle forces $u_a+v_a=2k$. The other $dk$ steps have to return the residual form to its strict staircase after translation by $-2k$. The signs acting there are exactly the signs of the $d$ residual orthogonal lines. Indeed the determinant on an odd middle block restricts to its unpaired line when the other two-dimensional summands are hyperbolic planes fixed by the chosen sign representative. There is no local system on the discrete choices of axes.

In rank $d$ the same distinguished orbit has $r=0$. Proposition~\ref{p:graph} now allows just the moves of a singleton by two into a vacant level, since successive signs differ. If the entries are written in decreasing order as $c+d+1-2a+2\mu_a$ for $1\le a\le d$, the condition is $\mu_1\ge\cdots\ge\mu_d$. The moves add one box. Thus signs cannot change and the return multiplicity is the number $f^{(k^d)}$ of standard tableaux of the rectangle with $d$ rows of length $k$. In using the rank-$d$ stalk here, one must exclude boundary contributions from other reachable simple objects. Every strict alternating IC is clean, as verified just below. With $d=0$ the residual count is one.

\subhead{Cleanness along the strict component}
Induct on forward moves from the clean centered staircase. For a clean input we may calculate a convolution stalk using compact supports on the inverse image of the input orbit alone. A hyperplane in the input, with last nonzero coefficient at the $a$th increasing level, raises that level by two. To see this, add suitable multiples of the higher vector to the lower ones and split off the lower blocks, whose leading forms do not change. The last vector is replaced by $t$ times itself. At a strict output the inverse fiber is an affine space of dimension $d-a$ from the nonisotropic row of the table. Its compactly supported cohomology lies in just the top allowed degree.

At a collision the inverse fiber is an affine bundle over the nonisotropic lines in a symmetric plane. On this $\C^\times$ the two opposite signs give the nontrivial quadratic local system, whose compactly supported cohomology vanishes. An isotropic inverse move would have given a repeated input part. Thus the convolution has only top-degree stalks on its support. Semisimplicity and the strict IC boundary inequality force every summand to be clean. Determinant translates and forward moves reach every strict list with these alternating signs. This proves the required assertion without assuming cleanness of general orbits.

\subhead{Counting}
For coinciding signs the total fixed multiplicity is consequently
\begin{equation}\label{eq:count}
 \frac{(nk)!}{(dk)!\,((2k)!)^r}\,2^{2kr} f^{(k^d)} .
\end{equation}
In the residual calculation the returned stalk has degree $-\delta_d$ for the residual staircase by cleanness, with $\delta_d=0$ if $d=0$. Restoring the input shift and the step shifts changes this to $-\delta_i-nk(n-1)+dk(d-1)$. The difference from $-\delta_i$ is even. This proves parity on the diagonal as well as the rank assertion. All shuffles have the same shifts. Opposite initial signs give zero.

On the representation side the diagonal pair tori require exactly $2k$ positions each, with two freely chosen vectors per position. On the residual positions $\GL_d$ asks for the character $\det^k$, with multiplicity $f^{(k^d)}$ by Schur--Weyl duality. This is \eqref{eq:count}. In nonzero central weight the determinant components of the two objects are disjoint. Additivity and the occurrence statement for the $T_k$ finish the proof.
\end{proof}

\subhead{A check in rank four}
For $d=2$, $r=1$, $k=1$, formula~\eqref{eq:count} gives $6\cdot 4=24$. The $24$ comes from selecting two residual positions, projecting them to $\wedge^2\C^2$, and filling each remaining position with one of two vectors. The answer is zero between the two sign choices even though their supports coincide.

\section{A matrix of functions from two modifications}\label{sec:project}

For a generator $F_i$, let $A$ be the graded internal endomorphism algebra for the $\Rep(\G)$-action. We use composition in the order $a\circ(1\star b)$ for the product of $a$ and $b$, as detailed in Section~\ref{sec:moment}. Thus
\begin{equation}\label{eq:internal}
 \Hom_{\G}(U,A)=\Ext^*(U\star F_i,F_i),\qquad
 \End(U\star F_i)=\big(\End(U)\otimes A^0\big)^{\G}.
\end{equation}
The second equality is in degree zero and uses rigidity. We write $A^0$ for degree zero without assuming any commutativity. A projection $P$ on $V\star F_i$ determines a matrix $(p_{ab})$ over $A^0$. In the corresponding description on $V^{\otimes 2}$, the two copies of this matrix act on the two tensor positions and multiply their coefficients in $A^0$. Consequently
\begin{equation}\label{eq:comm}
 [1\star P,\ \sigma(1\star P)\sigma]=0
 \quad\Longleftrightarrow\quad
 [p_{ab},p_{ef}]=0\quad\text{for every }a,b,e,f,
\end{equation}
where $\sigma$ is the Satake flip and $1$ denotes the identity on the outer $V$. This is an entrywise identity in $\End(V^{\otimes 2})\otimes A^0$. It does not follow from perverse semisimplicity.

For $r>0$ choose the summand $R$ of $V\star F_i$ obtained by moving a middle pair $c,c$ to $c+1,c+1$. For $d=0$ choose the summand with trivial determinant sign. The table in Section~\ref{sec:graph} shows that the decomposition has two summands. For $d>0$ the other one moves the largest singleton, and when $d=1$ it moves one copy of the middle odd level. Let $P$ be the projection to $R$. For $r=0$ put $P=0$.

We first give the two-step operator with its rotation term. This is a calculation on the spherical correspondence. It also fixes the sign conventions needed later. We use the same notation for a representation, its Satake sheaf and the operation of convolving with this sheaf.

\subhead{The two-step operator}
Let $L_0\supset L_1\supset L_2$ be successive modifications of length one with $L_0=O^n$. Write $Q_j=L_{j-1}/L_j$ and $y_j=c_1(Q_j)$. Position one is the outermost factor of the convolution. Set
\[
 u=c_1(z),\qquad \eta=2u,\qquad \h=-\eta .
\]
Thus $\eta$ is the weight of multiplication by $t$. Our parameter $\h$ is a generator of the complex polynomial ring of rotation cohomology. For the primitive parameter $u$ one multiplies both $\h$ and the moment generators by $-1/2$.

Let $\pi$ forget $L_1$. Over the locus $Z$ on which $t(L_0/L_2)=0$, the exceptional divisor $E$ with inclusion $\iota$ is a projective-line bundle $p:E\to Z$. In the plane $D=L_0/L_2$ the intermediate line is $Q_2$. The map $t:Q_1\otimes\C_\eta\to Q_2$ cuts out $E$. It vanishes transversally, as is seen in the family $t e_1=s e_2$, $t e_2=0$, with second vector spanning the intermediate line. Such a quotient is obtained by lifting the two basis generators, leaving the other generators zero. Thus
\begin{equation}\label{eq:normal}
 c_1(N_{E})=y_2-y_1-\eta,\qquad c_1(T_p)=y_1-y_2.
\end{equation}

\begin{lemma}\label{lem:flip}
On the two-fold convolution, with push to the endpoint implicit, the ordinary representation flip $\sigma$ and the tautological classes satisfy
\begin{equation}\label{eq:flip}
 \sigma=1+\iota_*p^*p_*\iota^*,\qquad
 \sigma y_1-y_2\sigma=\h\,1,\qquad
 y_1=\sigma y_2\sigma+\h\sigma.
\end{equation}
In the unrotated calculation, if the two axes have distinct torus weights, the induced map on their localized fixed flags is the plain interchange of the two orders. On a repeated individual axis it is the identity.
\end{lemma}
\begin{proof}
The correction factors through the closed exterior-square summand and acts on it by $\int_{\PP^1} c_1(N_E)=-2$. On the open cyclic quotient it is zero. The two simple summands are distinct and have multiplicity one. This proves the first formula with the usual tensor symmetry of \cite{MV}. It holds with rotation because the degree-zero intertwiner is determined by its underlying map. On $E$ one has
\[
 p^*p_*(y_1 a)-y_2p^*p_*a=a .
\]
For example, check it on $1,y_1$ over $Z$ using $p_*y_1=1$, $p_*y_1^2=c_1(D)$ and $p_*1=0$. This is a relative correspondence identity. Indeed $\PP(D)\times_Z\PP(D)$ has diagonal class $y_1^{\rm in}-y_2^{\rm out}$, by the section from the output line to the input quotient. Applying the Gysin maps gives the correction $\iota_*\iota^*$, multiplication by the divisor class $y_2-y_1-\eta$. Adding the identity part gives $-\eta$. For $n=1$ the divisor is empty and $Q_2=Q_1\otimes\C_\eta$, giving the same equation.

Forget rotation. At the two fixed lines with tangent weights $w,-w$, projective integration is $(a_1-a_2)/w$ and the normal Euler classes are $-w,w$. Adding the identity gives $(a_2,a_1)$. The formula holds with a coefficient complex from the last lattice. One way to check the base change is to express the correction as pullback to the exceptional flags, relative integration, and the map from cohomology with support on the divisor. Restriction back to the divisor composes the last map with the Euler class of its normal line. These are identities of correspondences before applying the action. At a fixed final lattice the same coefficient occurs in both orders, via the common final frame. A repeated axis gives a cyclic quotient outside $Z$.
\end{proof}

We next isolate the only multiplicity on which commutation is in question. Use $\ell_j$ for the operation on multiplicities which subtracts one at $j$ and adds one at $j+1$. In this free lattice the $\ell_j$ are linearly independent. Write $s_j=\ell_j+\ell_{j+1}$ for a singleton move and $b_j=2\ell_j$ for a pair move. Write $h=c+d-1$ when $d>0$.

\begin{lemma}\label{lem:diamond}
For $r>0$ there is exactly one common simple constituent $W$ of the two branches of $V^{\otimes2}\star F_i$. Each branch contains it once. Its list is obtained from $\lambda(d)$ by the following changes.
\begin{center}
\begin{tabular}{@{}lll@{}}\toprule
Case&Change&Paired and residual exponents at a chosen representative\\\midrule
$d=0$ & $b_c+b_{c+1}$ & one pair at $c+2$, no residual lines\\
$d=1$ & $2s_c=b_c+b_{c+1}$ & one pair at $c+2$, residual line at $c$\\
$d\ge2$ & $s_h+b_c$ & one pair at $c+1$, highest residual line at $h+2$\\
\bottomrule\end{tabular}
\end{center}
All unspecified pairs stay at $c$ and the other residual lines are unchanged.
\end{lemma}
\begin{proof}
Use Proposition~\ref{p:graph}. For $d\ge2$ the first moves have disjoint supports in the $\ell$-coordinates, so the second moves must be the first moves in the opposite order. The highest move is legal after the pair move. For $d=2$ it moves one of three entries of the same sign. In the opposite order the newly created odd pair must have the sign retained by the first branch. Otherwise any sign at the new level is either inherited or absent.

For $d=1$ the two formal possibilities are $(s_c,b_c)$ against $(b_c,s_c)$, or $(s_c,s_c)$ against $(b_c,b_{c+1})$. The first is excluded by the intervening level $c+1$ after $b_c$. In the second, exactly one sign agrees at $c+2$. For $d=0$ the first two lists agree and carry opposite signs. The second move has to remove both signed entries, which forces $b_{c+1}$. Multiplicity one along each branch is the one-step rule.
\end{proof}

\begin{prop}[Two-step projection]\label{p:P}
The entries of $P$ commute. They generate a copy of the coordinate ring of the orbit of idempotents of a constant rank $s$. One has $s\ge r$ and $n-s\ge r$, with $n-s>r$ if $d>0$. Proposition~\ref{p:algebra} and the order filtration in Section~\ref{sec:rigid} will force $s=r$.
\end{prop}
\begin{proof}
Put $P_{\rm in}=1\star P$. For $r=0$ the assertions are immediate. Otherwise, semisimplicity and Lemma~\ref{lem:diamond} reduce the commutator in \eqref{eq:comm} to the two copies of $W$. Restrict to the representative in the table and take cohomology equivariant for the same torus $S$ as in Section~\ref{sec:rank}, with coefficients extended to $Q=\operatorname{Frac}H^*(BS)$. This detects the entire multiplicity matrix on $W$. In fact its restriction contains the two copies of the nonzero open stalk of $W$ tensored with $Q$, as a direct summand. On this summand the operator acts by the original multiplicity matrix. No assertion about the faithfulness of a family of stalk functors on arbitrary derived morphisms is required.

\subhead{Localizing one outer modification}
For later use we give the precise restriction rule. On the outer modification space over a fixed output $x$, apply the natural map from cohomology to the cohomology on its $S$-fixed part, with the inner convolution as coefficients. It is invertible over $Q$. Indeed finite lattice flags embed in products of ordinary Grassmannians. Stratifying by the nonzero Pl\"ucker coordinates gives a finite filtration of the complement of the fixed part on whose strata a nonzero weight character has a nowhere vanishing semi-invariant trivialization. The open-closed triangle kills the complement after localization. Restriction commutes with an endomorphism of the inner coefficient complex. The subsequent restriction to fixed inner flags gives the direct restriction for the total flag by functoriality and proper base change. This gives two facts.
\begin{enumerate}[label=(\alph*)]
\item the inner endomorphism preserves the separate fixed components of the outer flag,
\item at an isolated fixed outer flag, it acts by its restriction at the inner output, in the frame determined by that flag.
\end{enumerate}
In fact restriction to any specified fixed outer flag is natural before localization, by proper base change. It need not give a direct summand. In the two-step commutator we will use just (a) on positive-dimensional components. For the exterior-power test below, the contributing fixed flags will be a finite set, closed inside a possibly larger fixed locus.

\subhead{The matrix for a single paired step}
Give a pair the block $H_b=\left(\begin{smallmatrix}0&t^b\\-(-t)^b&0\end{smallmatrix}\right)$. The two coordinate modifications are represented by $\diag(t,1)$ and $\diag(1,-t)$. Both take $H_b$ to $H_{b+1}$. They commute with $S$, with one another and with all the chosen modifications on other pairs. Let $x_a$ have just pair $a$ at $c+1$ and the unchanged residual staircase. Cleanness of $F_i$ implies that the fixed input flags contributing at $x_a$ are exactly the two axes of $a$. The open stalk of $R$ at $x_a$ has rank one, so $P$ there acts by a rank-one idempotent $P_a$ on the two-dimensional space over $Q$. This includes $d=0$, where the two lines of the symmetric plane give the two signs. Fix the input basis by a single trivialization at the original seed and the two indicated frames.

\subhead{The cases $d=0,1$}
At the chosen $W$ the fixed input must have all $r$ paired exponents equal to $c$. The two steps are therefore both on the indicated pair. There are four fixed flags with nonzero coefficients. The outer restriction rule gives $P_{\rm in}=1\otimes P_a$ in their basis. Both outer choices give exactly the same inner representative $x_a$ and the same homomorphism of tori. For opposite axes the product frames are literally equal in either order. For the same axis the length-two quotient is cyclic. Lemma~\ref{lem:flip} thus gives $\sigma P_{\rm in}\sigma=P_a\otimes1$.

\subhead{The case $d\ge2$}
There must be one paired and one residual step. The residual inverse move lowers the unique highest exponent by two. Its inverse line is unique since there is no higher level. Hence the two orders are exchanged by the distinct-weight formula in Lemma~\ref{lem:flip}, including the residual weight zero.

On the component with outer paired step, the inner output is the highest singleton move. Its largest exponent is $h+2$, whereas the largest exponent of $R$ is at most $\max(h,c+1)<h+2$. After a common positive translation the Jordan dominance order in Section~\ref{sec:clean} excludes this output from the closure of $R$. The inner projection is therefore zero there. On the other component it preserves the component. Its conjugate is consequently supported on the complementary order. Both products vanish. In this case no comparison of the entries of $P_a$ as the residual line varies is needed.

This proves the commutation on $W$ and therefore everywhere. By \eqref{eq:comm} the entries generate a commutative algebra. The trace is invariant and belongs to $\End(F_i)=\C$. An idempotent splits a free module into projective modules, so its trace is its locally constant integral rank $s$. The matrix factors through the smooth affine variety of rank-$s$ idempotents $X_{n-s,s}$, with kernel and image as the two subspaces. The map on coordinate rings is injective by transitivity and reducedness.

\subhead{Two lower bounds on the ranks}
Take the output with all $r$ pairs at $c+1$ and the unchanged residual staircase. Fixed flags from the clean seed use each pair exactly once, in any order, with either choice of axis. All outer flags that contribute are isolated in the fixed locus, and the frames chosen above commute. More explicitly the localized space is, up to a common shift and line,
\[
  \bigoplus_{\pi\in\mathfrak S_r}
  L_{\pi(1)}\otimes\cdots\otimes L_{\pi(r)},\qquad L_a=Q^2.
\]
On each summand the last projection acts by $P_{\pi(r)}$ in the last slot. Adjacent transpositions exchange the indicated factors and the summands by Lemma~\ref{lem:flip}. Restricting the outer axes successively justifies both assertions, since the ordered product for a fixed choice on every axis is independent of its order. The antisymmetrization of one nonzero vector from each $\im P_a$ is nonzero, as its terms lie in different summands. The same holds for $\ker P_a$.

Conjugate the last projector by permutations to get one operator per position. In the matrix description these operators multiply coefficients in the commutative subalgebra generated by the entries of $P$, so their product is $P^{\otimes r}$ over that subalgebra. Its restriction to the alternating summand is the matrix of the $r$-th minors. The same argument works for the complement. Thus the two nonzero vectors test $\wedge^r P$ and $\wedge^r(1-P)$. They imply $r\le s\le n-r$.

\subhead{Distinguishing the two ranks}
Suppose $d>0$. We claim
\begin{equation}\label{eq:strictwedge}
 \wedge^{r+1}(1-P)\ne0 .
\end{equation}
The case $r=0$ follows from $P=0$. Otherwise take the preceding output and in addition raise the highest residual exponent $h$ to $h+2$. The diagonal frame with entry $\sqrt{-1}\,t$ on this residual coordinate and ones elsewhere gives this operation. It commutes with all paired frames. In every contributing fixed flag each pair is used exactly once, as all paired input exponents must be $c$. The remaining step lies in residual weight zero. Its inverse must lower $h+2$, and the only line doing so is that highest line, by the first row of the table. This holds also for $d=1$. Conversely every order and every choice of one axis per pair gives a flag with input the seed.

Here are details on restriction when that highest line is a point of a larger fixed component. Write $D$ for the finite set of the $(r+1)!\,2^r$ flags just described. The restriction of the original coefficient to the fixed locus is supported on $D$ by cleanness. Its restriction to the open complement of $D$ is zero, so the closed-open triangle and localization identify the localized cohomology with the sum of its fibers over $D$.

To evaluate the last projection, group the flags by their prefix of length $r$. First restrict the outer correspondence to each of these specified prefix points, with the last convolution as coefficient. Proper base change and naturality intertwine the last projection with this restriction. Restrict next to the fixed last steps. The composite of these maps is exactly restriction to $D$ and is therefore an isomorphism over $Q$. There is no need to extend a matrix off a prefix point or to invert each intermediate restriction.

When the last label is a pair $a$, the final operator $1-P$ on its two choices is $1-P_a$. When that label is the residual one it is the identity, since the highest singleton output is outside the closure of $R$. Adjacent flips permute the ordered factors, by the same restriction to the two-step correspondence keeping all other flags fixed. Indeed for two adjacent labels the common length-two plane has distinct weights. Restriction of the correction in Lemma~\ref{lem:flip} to either order uses exactly the two lines in that plane, with the other lattice positions unchanged. The equal product frames identify their coefficient lines.

Thus one has the direct sum over permutations as above with one additional factor $Q$ for the residual label. Take one nonzero vector from each $\ker P_a$ and one from this last factor. All the conjugate complementary projections fix their ordered tensor. Its antisymmetrization is nonzero since its terms have different orders. This proves \eqref{eq:strictwedge}, so $n-s\ge r+1$.
\end{proof}

\section{Reconstructing the multiplication from the ranks}\label{sec:rigid}

This section is independent of the geometric origin of the algebra. The main issue is that a rank calculation alone cannot distinguish a polynomial algebra from an enlargement with poles along a divisor. We first construct symbols with the order filtration. We then compare this filtration with the given grading and use fiber derivatives to remove possible poles.

Fix $0\le r\le n/2$, $d=n-2r$, $K=K_{n-r,r}$, $X=\G/K$, $M=M_i$ as in Section~\ref{sec:rank}. Put $B=\OO(X)$. Let $z_{2a}$ denote the coefficient of degree $2a$ in the characteristic polynomial, regarded as an invariant on $\g^*$, and use its PBW symmetrization in the enveloping algebra when appropriate. For the rest of this section degrees are half cohomological degrees.

\begin{criterion}\label{thm:rigid}
Let $E_\h$ be a flat nonnegatively graded $\C[\h]$-algebra, with rational $\G$-action, $\deg\h=1$, and a graded equivariant quantum moment map $\mu_\h:\U_\h(\g)\to E_\h$ satisfying
\[
 [\mu_\h(v),u]=\h\,v(u),\qquad v\in\g,\ u\in E_\h.
\]
Write $A=E_\h/\h E_\h$ and $\mu$ for its classical moment map. Assume the following.
\begin{enumerate}[label=(\alph*)]
\item There is an equivariant unital embedding $B\subset A^0$.
\item The elements $\mu(z_2),\ldots,\mu(z_{2r})$ are algebraically independent and generate $R=A^{\G}$.
\item The center of $\G$ acts trivially on $A$. For every $T_k$ in Section~\ref{sec:rank}, $\Hom_{\G}(T_k,A)$ is free over $R$ for left multiplication of rank $\dim T_k^M$.
\end{enumerate}
Then the ordinary moment map and the given copy of $B$ induce an equivariant graded isomorphism
\begin{equation}\label{eq:symbol}
 \OO(T^*X)\ \xrightarrow{\ \sim\ }\ A .
\end{equation}
Moreover $E_\h$ is the Rees algebra of the differential operators on $X$ twisted by an invariant Lie algebra character of $\mathfrak k=\operatorname{Lie}K$, with its quantum moment map.
\end{criterion}
\begin{proof}
Put $E=E_\h/(\h-1)$ with the filtration induced by degree. Flatness and nonnegative grading identify $E_\h$ with its Rees algebra. Explicitly homogeneous lifts of a graded vector space basis of $A$ form a $\C[\h]$-basis by successive division by $\h$ and torsion freeness. The degree-zero copy of $B$ therefore lifts canonically. Let $P$ now denote the subalgebra of $E$ generated by $B$ and $\mu_1(\g)$, with its own order filtration, where functions have order zero and $\g$ order one. At this stage the two filtrations on $P$ could differ. In this section only, $P$ denotes this subalgebra, independently of the idempotent of Section~\ref{sec:project}.

\subhead{Step 1. Local form of a quotient}
There is a surjection $B\rtimes\U(\g)\to P$, using the infinitesimal action on $B$. Interpret the source as the enveloping algebra of the action Lie algebroid $X\times\g$. Its sheaf localizes over $X$ because commutation with a function lowers order. More explicitly, localize the order pieces and the intersections with the kernel as left function modules. The commutator rule extends the operators to fractions by the quotient rule, and the localized kernel remains stable under left and right multiplication by functions and infinitesimal operators. Exactness of localization gives the induced order filtration on the quotient. On a product chart for the principal bundle $\G\to X$, its algebra is
\[
  D(U)\otimes\U(\mathfrak k).
\]
Indeed invariant vector fields on $U\times K$ split into horizontal vector fields and invariant vertical ones, with the sign on the vertical bracket chosen consistently. The PBW theorem verifies this presentation with the total order filtration. For the present $X$ one can choose bases of the two complementary subspaces on Grassmannian charts and use principal open refinements in affine space.

Every two-sided ideal on such a chart is $D(U)\otimes J$ for an ideal $J\subset\U(\mathfrak k)$. To see this, expand an element in coordinate derivatives. Repeated commutation with the coordinates extracts the top coefficients in $\OO(U)\otimes\U(\mathfrak k)$. Clear the scalar denominators. Differentiating the resulting polynomial by commutators extracts its top constant coefficients in $J$. Subtract the corresponding terms and descend in polynomial degree, then in derivative order. The converse inclusion is automatic.

On overlaps the vertical algebra is conjugated by a $K$-valued function. Two-sided ideals are $K$-stable since $K$ is connected. Equivalently the fiber of the vertical ideal at the base point determines it everywhere by $\G$-equivariance. It is proper because the nonzero quotient has invariant support on a transitive space.

Write $D_0=\gr(\U(\mathfrak k)/J)$ for the quotient PBW filtration. In the fiber at the identity coset choose the $K$-stable complement $\mathfrak p=\mathfrak p_{n-r,r}$ of $\mathfrak k$. The preceding calculation identifies the order symbols, as graded equivariant modules, with
\begin{equation}\label{eq:PBW}
  \gr_{\rm ord}P
  =\Gamma\big(X,\G\times^K(\Sym\mathfrak p\otimes D_0)\big).
\end{equation}
For clarity, on changing section a horizontal lift may acquire a vertical component. The chosen equivariant splitting of the action algebroid as a vector bundle removes this ambiguity for the symbols. The initial ideal is generated by the vertical initial ideal. Passage to global sections is exact at every order because $X$ is affine. The quotient of \eqref{eq:PBW} by positive vertical degrees is $\OO(T^*X)$.

\subhead{Step 2. The generic fiber and the vertical ideal}
On $\mathfrak p$ write an element as $\left(\begin{smallmatrix}0&B_1\\B_2&0\end{smallmatrix}\right)$. Its characteristic polynomial is $t^d\det(t^2-B_2B_1)$. For the $r$ distinct nonzero roots of the polynomial in $t^2$, the image of $B_1$ and the kernel of $B_2$ split the larger space. Diagonalizing $B_2B_1$ thus identifies the fiber over an algebraic closure of the generic field with one $K$-orbit of stabilizer $M$. It is reduced because the coefficient map has full rank on the diagonal slice there, by the Vandermonde determinant. Consequently the geometric generic fiber of $T^*X$ over the $r$ coefficients is $\G/M$.

In particular the principal symbols of the $r$ even central elements are algebraically independent already on the zero-vertical quotient. Denote the corresponding polynomial algebra of operators by $Z\subset P$. Its image is precisely $E^{\G}$, by (b) and induction on the given filtration. On $\Hom_{\G}(T_k,E)$, (c) gives the same rank over $Z$ as in the classical fiber.

Indeed choose homogeneous lifts of a basis modulo the positive-degree ideal of $R$. They generate by induction on degree, and freeness and the rank make them independent. Lifting this basis again to the filtered module proves freeness by taking leading terms for the given filtration. Here taking invariants or a fixed multiplicity space commutes with associated graded by reductivity. The symbols on the vertical quotient imply that the top orders of the chosen generators of $Z$ are exactly $2,4,\ldots,2r$.

If $D_0$ has a nonzero positive piece, let $j$ be the first such degree. Quotient \eqref{eq:PBW} by vertical degrees $>j$. The submodule of vertical degree $j$ and the quotient of degree zero have the ordinary coefficient action of $Z$ on symbols, since any added positive vertical term raises the vertical degree. By the generic-fiber computation and Frobenius reciprocity their ranks on $\Hom_{\G}(T_k,-)$ add up to
\[
 \dim T_k^M+\dim\Hom_M(T_k,(D_0)_j).
\]
The second term is positive for some $k$. Indeed the center of $\G$ acts trivially by conjugation on $(D_0)_j$. Every such $M$-type occurs in the restriction of a centrally trivial $\G$-module by the surjection $\OO(\G/Z(\G))\to\OO(M/Z(\G))$ and reductivity, and then in some $T_k$. For the rank comparison one may choose homogeneous independent elements over the graded polynomial ring, lift them equivariantly to order symbols, then to $P$. A polynomial relation over $Z$ would contradict their independence in its highest total order. Here and throughout, $Z$ acts by left multiplication. It need not commute with the functions in $P$. This exceeds the available rank in $E$, contradicting (c).

Thus $D_0=\C$. The vertical algebra is evaluated at a $K$-invariant Lie algebra character $\chi$, and $P$ with its order filtration is the algebra of twisted differential operators $D^\chi(X)$. In particular $\gr_{\rm ord}P=\OO(T^*X)$.

For the classification of homogeneous twisted sheaves
of differential operators by invariant stabilizer characters,
see \cite[Chapter 1, \S2, Theorem 2.4]{Mil}. Chen uses this
classification in \cite[proof of Theorem 5.1]{C}.
Here we must also compare the order filtration with the given
filtration and rule out poles along the discriminant.

\subhead{Step 3. Comparison of filtrations}
The filtered inclusion $P\to E$ gives a possibly noninjective map $\phi:\OO(T^*X)\to A$. On the polynomial coefficient ring the map is injective by (b). Any nonzero $\G$-stable ideal of $\OO(T^*X)$ meets that ring nontrivially. In fact localization to the generic point preserves a nonzero ideal since $T^*X$ is integral. After extending the generic field to its algebraic closure the fiber is the transitive reduced variety $\G/M$, whose only nonzero $\G$-stable ideal is the unit ideal. Faithful flatness and clearing a denominator prove the assertion. Applying it to the kernel proves injectivity of $\phi$.

Both sides have the same rank on every $T_k$. The image therefore becomes all of $A$ after inverting the nonzero elements of $R$. This follows on all isotypic pieces since the $T_k$ contain every centrally trivial irreducible and the coefficient functor is exact. The moment image is central modulo $\h$. Torsion freeness from (c) now embeds $A$ into $\OO(T^*X)\otimes_R\operatorname{Frac}(R)$, so $A$ is commutative.

\subhead{Step 4. Excluding poles}
The first commutator modulo $\h^2$ gives $A$ a Poisson bracket of degree $-1$. On $\OO(T^*X)$ it is the cotangent bracket, since the lifted functions commute and the moment relation gives the bracket with every vector field from $\g$. These elements generate the cotangent algebra. By the quotient rule the bracket continues to agree on the common localization. For $f\in B$, the operation $\{f,-\}$ on rational functions is vertical differentiation along $df$, up to a fixed sign.

Take $u\in A$ homogeneous of degree $m$. Any $m+1$ such differentiations kill $u$. Choose global regular functions $f_1,\ldots,f_{\dim X}$ whose differentials form a basis on an open neighborhood of a given point of $X$. Their existence follows from smoothness and affineness. On the generic fiber over $X$, these are independent translation directions. A rational function over a characteristic-zero field killed by all derivatives of order $m+1$ is a polynomial of degree at most $m$, by the one-variable assertion in each coordinate and comparison of coefficients. For a nonzero $u$ this polynomial is homogeneous of degree $m$. Indeed the identification in Step 3 respects fiber dilations, which act even on fractions with inhomogeneous denominators, and $u$ is a weight-$m$ vector.

If $m=0$ one needs regularity on the base as well. Write $u=a/s$ with $a\in\OO(T^*X)$ and $s\in R\setminus0$. The denominator restricts on every fiber to the same nonzero polynomial in homogeneous frames from $\G\to X$. On a product chart a linear functional on fiber polynomials sending $s$ to $1$ then recovers $u$ from $a$ as a regular base function. Hence $A^0=B$.

For $m>0$, take fiber coordinates in the frame $df_1,\ldots,df_{\dim X}$. For each multi-index $\alpha$ of size $m$, apply the corresponding product of the $m$ derivations $\{f_j,-\}$, with the common sign chosen as above. The result is $\alpha!$ times the coordinate coefficient of that monomial and lies in $A^0=B$. Such neighborhoods cover $X$. This proves surjectivity, including over singular coefficient values.

Finally the equality of associated graded algebras gives $P=E$ with its given filtration by induction on degree. Passing to Rees algebras proves the last assertion.
\end{proof}

\section{The quantum moment map on every generator}\label{sec:moment}

We return to cohomological degrees. First work with graded Ext, keeping the construction of the dg action for Section~\ref{sec:mixed}. For $F$ either a seed in the relative category or the spherical unit $\bfone$, denote its rotated internal algebra by $A_\h(F)$. Its definition is \eqref{eq:internal} with all Ext degrees and rotation retained. More explicitly it is the direct sum of $U\otimes\Ext^*(U\star F,F)$ over irreducible $U$. Its product contracts first the inner argument and then the outer one. For $a:U\star F\to F$, $b:W\star F\to F$, the product is represented by $a\circ(1_U\star b)$. For arbitrary $U,W$ this convention gives
\begin{equation}\label{eq:matrix}
 \Ext^*(U\star F,W\star F)
 =\big(\Hom(U,W)\otimes A_\h(F)\big)^{\G}.
\end{equation}
It follows by moving $W$ across via its dual. Composition is ordinary matrix multiplication with entries multiplied in the given order. The formula uses only rigidity in the category of degree-zero spherical morphisms. The rotation lifts of the seed characters can be seen on a normal-form block of exponent $b$ by compensating rotation by the scalar $z^{c-b}$ on that block. The resulting copy of $R_{\rm rot}$ in the stabilizer preserves the component characters. Rotation yields no new local systems because the component group is unchanged.

\subhead{Forgetting rotation}
In the relative case rigidity and Proposition~\ref{p:rank} give even, nonnegative Hom groups between translates in the same block, and zero groups between distinct blocks. Indeed a nonzero central weight changes determinant valuation. Every centrally trivial representation occurs in some $T_k$. The analogous spherical assertions follow from the flag computation in Section~\ref{sec:spherical}.

In the spectral sequence for adjoining rotation, the connected torus acts trivially on cohomology. Evenness gives degeneration, and homogeneous lifts of a vector-space basis give freeness over $\C[\h]$ and reduction to the ordinary Hom groups. The ordinary degree-zero tensor identifications therefore lift uniquely, including their coherence diagrams. Equivariant lifts of the Satake objects also follow directly from their orbit IC description. All internal algebras have trivial scalar-center action.

\subhead{A tautological operator}
For any object $M$ in either module category let $y(M)$ act on $V\star M$ by the first Chern class of the length-one quotient. This is the action of a spherical endomorphism, so it is natural for all graded morphisms of $M$. Define
\begin{equation}\label{eq:Y}
 \mathsf{Y}(M)=y(M)-\frac{n+1}{2}\h\,1,\qquad
 \Omega_{V,U}=\sum_{a,b}E_{ab}\otimes d\rho_U(E_{ba}).
\end{equation}
We explain the scalar shift in Section~\ref{sec:rotation}. For now any fixed scalar shift gives the same two-step relation. On $V\star U\star M$ write $\mathsf{Y}(M)_{13}$ for the operator transported past $U$ by the ordinary representation flip between the first two places.

\begin{lemma}\label{lem:quantum}
For every finite-dimensional representation $U$ one has
\begin{equation}\label{eq:transport}
 \mathsf{Y}(U\star M)=\mathsf{Y}(M)_{13}+\h\Omega_{V,U}.
\end{equation}
The invariant matrix $\mathsf{Y}(F)=\sum E_{ab}\otimes\mu_F(E_{ba})$ then gives an equivariant algebra map $\mu_F:\U_\h(\g)\to A_\h(F)$ with $[\mu_F(v),a]=\h\,v(a)$.
\end{lemma}
\begin{proof}
For $U=V$ this is exactly Lemma~\ref{lem:flip}, because $\Omega_{V,V}$ is the transposition. Passing over two successive factors adds the two split Casimirs, which is the tensor-product rule for the derivative of a representation. Naturality gives direct summands. This proves the formula for polynomial representations, including $\det$. Apply the formula for $\det$ to $M'=\det^{-1}\star M$ and solve for the operator on $M'$. The correction changes sign, which is the required formula for $\det^{-1}$. This gives every rational representation.

For a homogeneous map $a:U\star F\to F[m]$, naturality says $\mathsf{Y}(F)(1\star a)=(1\star a)\mathsf{Y}(U\star F)$. The coefficient of $E_{ab}$, evaluated at $v\in U$, gives
\[
 \mu_F(E_{ba})\,a(v)-a(v)\,\mu_F(E_{ba})
       =\h\,a(d\rho_U(E_{ba})v).
\]
These vectors span the internal algebra. The matrix is invariant, so specializing the last equation to $a(v)=\mu_F(x)$ gives the defining Lie relation. This proves the lemma.
\end{proof}

\subhead{The invariant polynomials}
Write $D_\h=A_\h(\bfone)$ for the internal spherical algebra and $D_0=D_\h/\h$. The functor sending a spherical object to its action on $F$ gives a homomorphism $D_\h\to A_\h(F)$ preserving the displayed matrices. Let $z_j$ be the elementary symmetric coefficients in $\det(\lambda I-X)$, with sign $(-1)^j$ in that polynomial. In the classical fiber the entries of $\mathsf{Y}$ are central by Lemma~\ref{lem:quantum}. For a seed set $A_0(F_i)=A_\h(F_i)/\h$, the graded algebra denoted by $A$ in Section~\ref{sec:project}.

Cayley--Hamilton gives one monic equation of degree $n$ for $y(\bfone)$ with coefficients $\mu_{\bfone}(z_j)$. There is another, from the projective bundle of line quotients of the standard $n$-space, with universal Chern classes $c_j$. These use the same scalar action. Indeed modulo rotation the two pullbacks from the unit agree on the one-step correspondence. The exact sequences for $L_1/tL_1$ and $L_0/tL_0$ differ only by replacing $Q_1$ by $Q_1\otimes\C_\eta$, which has the same classical Chern class. Since $1,y,\ldots,y^{n-1}$ are independent over the base by the projective bundle formula, comparison gives
\begin{equation}\label{eq:center}
 \mu_{\bfone}(z_j)\bmod\h=c_j,\qquad
 \mu_{F_i}(z_j)\bmod\h=c_j|_{BH_i}.
\end{equation}
The second assertion follows by acting with the endomorphisms of the unit. In particular the even generators restrict to $(-1)^j e_j(x^2)$ for $z_{2j}$. This calculation fixes the invariant subring without choosing an isomorphism of abstract polynomial rings.

\begin{prop}\label{p:algebra}
For each seed the projection rank of Proposition~\ref{p:P} is exactly $s=r$. With $X=X_{n-r,r}$ one has equivariantly, with the indicated moment maps,
\[
 A_0(F_i)=\OO(T^*X),\qquad A_\h(F_i)=D_\h^{\chi_i'}(X)
\]
for an invariant stabilizer Lie algebra character $\chi_i'$.
\end{prop}
\begin{proof}
Write $E=A_\h(F_i)/(\h-1)$. The invariant algebra of $E$ is a polynomial algebra of transcendence degree $r$ by \eqref{eq:center}, cleanness and the given-filtration argument of Criterion~\ref{thm:rigid}. Set $e=\min(s,n-s)$. Use Step 1 and the zero-vertical quotient in Step 2 of that criterion with the embedded functions on $X_{n-e,e}$, taking the complementary idempotent if $s>n/2$. These steps precede the use of the rank bound. They show that the first $e$ even central operators in $E$ are algebraically independent since their order symbols restrict to independent coefficients on the cotangent bundle. Thus $e\le r$. Proposition~\ref{p:P} gives $e\ge r$. If $d=0$ this forces $s=r=n/2$. If $d>0$, \eqref{eq:strictwedge} excludes $n-s=r$, again giving $s=r$.

With equality, the embedding required in (a) is the one given by $P$. For (b), cleanness identifies the invariant algebra with $H^*(BH_i)$, and for (c), multiplication by an invariant on the left is postcomposition on the target $F_i$. The hypotheses now follow from \eqref{eq:center}, Lemma~\ref{lem:quantum} and Proposition~\ref{p:rank}. This proves the two claims, using a prime on the character to distinguish it from the finite sign character.
\end{proof}

\section{Generation of the spherical morphisms}\label{sec:spherical}

The commutator identifies a map from the asymptotic enveloping algebra. We need to know that this accounts for every spherical morphism. We supply the type A computation to make explicit the tensor action and the rotation coordinate used here.

\begin{prop}\label{p:spherical}
For the spherical unit the map of Lemma~\ref{lem:quantum} is an isomorphism
\[
 \U_\h(\g)\xrightarrow{\ \sim\ }D_\h.
\]
The graded spherical category on representation objects is the category on free right modules $U\otimes\U_\h(\g)$ with equivariant graded Hom. The tensor product uses the left action $x\cdot m=\h\,x(m)+mx$ on a right module, where $x(m)$ denotes the infinitesimal group action.
\end{prop}

\subhead{The ordinary stalk calculation}
Fix $m=nk$ and consider the endpoint $t^k O^n$ of $m$ positive standard modifications. The fiber is the complete flag variety $\mathcal B_\lambda$ stable under a nilpotent with $n$ Jordan blocks of length $k$, with $\lambda=(k^n)$. Its dimension is $b=kn(n-1)/2$. Proper base change gives the complex $R\Gamma(\mathcal B_\lambda)[2b]$ at this endpoint. By adjunction to the inclusion of this point, the underlying nonequivariant graded maps from $V^{\otimes m}$ to $\det^k$ are the graded dual of that stalk. The $y_j$ act by multiplication by the Chern classes of the successive one-dimensional quotients on the stalk.

For the cell decomposition by stable hyperplanes see \cite[\S\S3.4--3.8]{Fr}. We give the dimension count in the dual convention, starting with a stable line in the kernel. For a general partition $\lambda_1\ge\cdots\ge\lambda_a$ use bottom vectors of the ordered Jordan strings as a basis. Stratify the line by its last nonzero coordinate $j$. The stratum is $\A^{j-1}$ and the family of quotients has constant Jordan type $\lambda^{(j)}$, obtained by shortening row $j$ and sorting. To add a bottom vector of an earlier string, let $A$ denote the nilpotent and let $l'\ge l$ be the lengths of the earlier and current strings. The map sending the generator of the current string to $A^{l'-l}v$, with $v$ the earlier generator, commutes with $A$. Adding multiples of these maps to the identity gives triangular changes of basis. They provide a regular trivialization of the remaining flag family over this cell.

Induction gives an affine paving, total Betti number $m!/\prod_i\lambda_i!$ and dimension $\sum_i(i-1)\lambda_i$. For the latter, shortening at the last row of a group of equal lengths attains the maximum in the recursion. One may reverse the flag notation when labeling the successive quotients. The initial case $m=0$ is a point.

All these groups are even. The connected equivariance group, with or without rotation, has even cohomology. Its spectral sequence gives a free module on lifts of the ordinary maps, with reduction to the latter after setting the positive base classes to zero. Adding determinant translations and taking summands proves the spherical parity and base change used above independently of the claim of Proposition~\ref{p:spherical}.

\subhead{Why the top linear forms suffice}
Let $x_1,\ldots,x_m$ be the labeled Chern classes. For a homogeneous top functional $l$ on the cohomology of the fiber put
\[
 \mathcal P_l(z)=l\left(\exp\left(\sum_{a=1}^m z_a x_a\right)\right).
\]
We use the same map on all linear forms, extending a homogeneous one by zero in other degrees. Precomposing with a polynomial in the $x_a$ acts by the corresponding constant-coefficient derivatives.

Refining the filtration by the kernels of successive powers of the nilpotent gives a closed product of $k$ ordinary full flag varieties of rank $n$. Integration on this product defines a top functional. Its polynomial is a nonzero scalar times the product of $k$ Vandermonde determinants on disjoint groups of $n$ variables. Indeed integration on the ordinary flag variety is alternating in the Chern roots in top degree, which is the minimum possible degree of a nonzero alternating polynomial. Nonvanishing follows by successive projective bundle integration. Every permutation of the variables occurs by precomposition with the adjacent flips of Lemma~\ref{lem:flip} at $\h=0$. The maps extend to the full cohomology of the fiber because these flips are operators on that cohomology. When precomposing a functional with a permutation, the permutation fixes the constant class $1$ by the correspondence formula, since integration of $1$ along a projective line is zero.

For a partition $\lambda$ of $m$, let $B_\lambda$ be
the span of all partial derivatives of the Garnir
polynomials of shape $\lambda$, each a product of one
Vandermonde determinant per column, with all bijective
labelings allowed. The lower bound below is due to
Bergeron and Garsia \cite{BG}, as explained in
\cite[\S3.4.6, p.~24]{Hai}. We include the leading-term
argument in the form needed here. Compare the proof of
\cite[Theorem 2.3]{ABB}, which gives a basis and the
exact dimension. We need only the inequality
\begin{equation}\label{eq:Vander}
 \dim B_\lambda\ge \frac{m!}{\prod_j\lambda_j!}.
\end{equation}
For row $j$ let $h_j$ be the height of column $\lambda_j$. Place label $m$ in this column and differentiate $h_j-j$ times in $z_m$. The highest remaining power is $z_m^{j-1}$ and its coefficient is a nonzero multiple of the product for $\lambda^{(j)}$. Any labeling of the shortened columns can be obtained in this way. Differentiating in the other variables gives all their derivatives as leading coefficients, with linear combinations taken at fixed $j$. Filtering by degree in $z_m$ proves $\dim B_\lambda\ge\sum_j\dim B_{\lambda^{(j)}}$. Induction and $\sum\lambda_j=m$ give \eqref{eq:Vander}.

The functionals generated by top maps, flips and Chern classes therefore have dimension at least the full Betti number. The map $l\mapsto\mathcal P_l$ need not be assumed injective to obtain this lower bound. This proves generation over the ordinary point.

\begin{proof}[Proof of Proposition~\ref{p:spherical}]
The top functionals lift to degree-zero spherical maps by the even spectral sequence and the top dimension bound. They are ordinary intertwiners. In the classical fiber the operators $y_j$ are transported copies of the generating matrix by \eqref{eq:transport}. To compare with $T_k$, convolve the maps to $\det^k$ on the left by $\det^{-k}$. This is an equivalence and uses only invertible representation objects. Reordering the resulting word uses degree-zero intertwiners. The generated subalgebra thus accounts for all maps modulo positive base classes. It includes the base classes by \eqref{eq:center}. Induction in the grading proves surjectivity on each $T_k$, hence on the entire classical algebra since determinant components exclude nontrivial central weights.

The kernel in $\Sym\g$ is a $\G$-stable ideal meeting the invariant coefficient ring trivially by \eqref{eq:center}. The geometric generic fiber of the coefficient map consists of a single regular semisimple orbit, reduced by the Vandermonde test. The generic-fiber argument of Criterion~\ref{thm:rigid} proves injectivity. Both the source and target in the rotated comparison are graded flat over $\C[\h]$ by PBW and the stalk calculation. Reduction modulo $\h$ is the isomorphism just proved. The graded comparison follows by induction on degree.

Finally the graded Hom description follows from \eqref{eq:matrix}. For the tensor assertion, an entry of a morphism of the outer free objects acts on the inner factor by $x\mapsto \h\,d\rho_U(x)+1\otimes x$ for every generating $x$, by \eqref{eq:transport}. A representation intertwiner acts by its usual matrix. Internal matrix composition gives the assertion for all polynomial entries and hence their invariant tensors. This is exactly the free Harish-Chandra bimodule tensor product. On three factors both descriptions add the three infinitesimal actions, so their identifications use the same associator.
\end{proof}

\clearpage
\section{Simultaneous formality of the action}\label{sec:mixed}

The graded descriptions in Sections~\ref{sec:moment} and~\ref{sec:spherical} have to respect composition and convolution at the level of complexes. Two issues arise. In a triple convolution the precision needed for the intermediate lattice depends on the parentheses. Also, the Hodge weights of a map depend on its source and target. We resolve the first issue by retaining levels in the category of operations and the second by retaining word labels until after the formality argument.

Chen and Yi prove pointwise purity and formality of the
de-equivariantized Ext algebra of their object $e$
in \cite[Theorems 31 and 35]{CY}. See also
\cite[Theorems 36 and 37]{CY} for semisimplicity and the
abelian equivalence. Here we seek a single comparison
for all word morphisms, their compositions, the spherical
action, and the functor forgetting rotation.

A spherical word is a list of letters $V,\det^{-1}$, possibly empty. A relative word ends in a seed $F_i$ preceded by such a list. The empty spherical word evaluates to the unit. Keep different labels even if they evaluate to isomorphic objects. The product and the left action on labels are concatenation. The category on words has these discrete labels and the full complexes of morphisms between their values.

\begin{theorem}[Simultaneous formality on words]\label{thm:formal}
Over $\C$, the two categories on words, their product and left action, with and without rotation, and the functor forgetting rotation are simultaneously equivalent to their graded cohomology data with zero differentials. The equivalences preserve labels and induce the canonical identifications on cohomology. They include the action of the cochains of the rotation classifying space and their augmentation.
\end{theorem}

The proof has three parts. First we construct one correspondence for a whole flag. Lemma~\ref{lem:substitution} identifies its subdivisions, and Lemma~\ref{lem:lan} removes the levels. Next we compare with Betti sheaves and compute the weights of all morphisms in Lemma~\ref{lem:words}. Finally we use the word labels to put these morphisms on a common weight grading. This last step keeps the product, action and scalar maps together.

The pointwise purity argument in Section~\ref{subsec:weight} uses the geometry of Sections~\ref{sec:clean} and~\ref{subsec:finite}--\ref{subsec:flags}, together with ordinary properties of pure Hodge modules. In particular the weight calculations used earlier do not presuppose the theorem.

\subsection{Finite supports, precisions and shifts}\label{subsec:finite}

Write $C_gH=gHg^*$ and let $\Lambda_j$ consist of skew matrices of entry valuation at least $j$. At level $b\in\mathbb Z_{\ge0}$ take
\begin{equation}\label{eq:level}
 a_b=2b,\qquad m(b)=4nb+1,\qquad k(b)=m(b)+2b .
\end{equation}
Use the following finite spaces with their reduced structures.
\begin{align*}
 S_b&=\{L\mid t^b O^n\subset L\subset t^{-b}O^n\},\\
 M_b&=\coprod_{|N|\le 2nb}
   \{H\in\Lambda_{-2b}/\Lambda_{m(b)}\mid \operatorname{val}\det H=N\}.
\end{align*}
The first is projective, since it is the closed locus of $t$-stable subspaces in a finite union of Grassmannians. The disjoint union in the second line retains the determinant component. Only $N\equiv c\bmod 2$ occurs. For a pole bound $a$, the inequality $m>N+(n-1)a$ makes the determinant condition independent of the lift modulo $t^m$, by multilinearity. It holds on $M_b$. The leading determinant coefficient is invertible on each listed piece. When $n$ is odd the relative level $M_0$ is empty. The spherical level $S_0$ always contains the unit.

Let $J_b=G(O/t^{k(b)})$ and write $D_b=J_b$ or $J_b\rtimes R_{\rm rot}$ according to the choice of equivariance. Denote the quotient stacks by $\mathcal S_b=[S_b/D_b]$ and $\mathcal M_b=[M_b/D_b]$. The congruence subgroup of order $k(b)$ acts trivially since $k(b)\ge 2b$ and $k(b)\ge m(b)+a_b$. Rotation on $M_b$ includes the factor $z^{-2c}$ of Section~\ref{sec:clean}. For $b'\ge b$ let $\mathcal X_{b'|b}$ use the support conditions of $\mathcal X_b$ at the precision and group order of $\mathcal X_{b'}$, for $\mathcal X=\mathcal S,\mathcal M$. Our transition is
\begin{equation}\label{eq:transition}
 \mathcal X_b\xleftarrow{\ \rho\ }\mathcal X_{b'|b}
        \xrightarrow{\ j\ }\mathcal X_{b'},\qquad j_*\rho^* .
\end{equation}
Here $j$ is closed. The map $\rho$ forgets extra coefficients and changes the acting group by a quotient with unipotent kernel. The supports exhaust the two loop spaces. Indeed, on the component of valuation $N$ with pole bound $a$, the adjugate formula gives entry valuations of $H^{-1}$ at least $-N-(n-1)a$. Conversely bounds on both a matrix and its inverse bound $|N|$. At a fixed support the available precisions and group orders are cofinal, using \eqref{eq:transition} before the closed extension.

\subhead{Orbits at finite precision}
For two lifts $H,H'$ of a form in $M_b$, the matrix $H'H^{-1}$ differs from $1$ in order at least $q=\min(k(b),m(b)-N-(n-1)a_b)>0$. Its binomial square root $u$ has $uH=Hu^*$ and $C_uH=H'$. This gives one jet orbit for each list in the support.

Moreover the full and the jet stabilizer have the same image modulo $t^q$, by applying this correction to an approximate isometry. The remaining kernels are subgroups of congruence groups and are pro-unipotent or unipotent. This identifies the component groups and the reductive cohomology used earlier. With rotation the compensating one-parameter subgroup of Section~\ref{sec:moment} gives the same assertion. There are finitely many orbits since the entries of the list are bounded below and their sum is bounded above.

\subhead{Local equidimensionality}
For a relative component multiply by $t^{2b}$ and put $r=N+2nb$. In the resulting affine space of integral skew jets, the determinant has only powers of parity $c$, since replacing $t$ by $-t$ multiplies it by $(-1)^n$. On the open set where its coefficient of degree $r$ is nonzero, the component is cut out by $(r-c)/2$ equations. Each irreducible component therefore has codimension at most $(r-c)/2$. Conversely, for a nonnegative list of sum $r$ with $o$ odd entries, the orbit codimension of Section~\ref{sec:clean} satisfies
\[
 \sum_{i<j}\min(\lambda_i,\lambda_j)+\frac{r-o}{2}
 \ \ge\ \binom{o}{2}+\frac{r-o}{2}\ \ge\ \frac{r-c}{2}.
\]
The first inequality counts pairs of odd entries, and $o\equiv c\bmod 2$ gives the second. Finiteness of the orbits proves equality for every irreducible component.

For $S_b$ fix the lattice index. The extremal list with this sum is obtained by starting at $-b$ in every entry and filling entries up to $b$, largest first. Its orbit closure contains every list with that index. Indeed if two entries $a'\le d'$ are strictly inside the bounds, replace them by $a'-1,d'+1$. Iterating increases the sum of squares and ends at the extremal list. The original pair is a specialization of the new pair, by the lattices spanned by the columns of
\[
 \begin{pmatrix} t^{a'} & zt^{a'-1}\\0&t^{d'}\end{pmatrix}
 \quad (z\in\mathbb A^1).
\]
The fixed-index piece is thus irreducible since the jet group is connected.

\subhead{The dimension correction}
For a pole bound $a$ and positive precision $m>N+(n-1)a$ put
\begin{equation}\label{eq:shift9}
 D(m)=\dim(\Lambda_0/\Lambda_m)=\binom{n}{2}m+n\lfloor m/2\rfloor,
 \qquad T(m,N)=D(m)-\frac{nN-c}{2}.
\end{equation}
The dimension of a jet orbit of type $\lambda$ is $\delta(\lambda)+T(m,N)$. For integral matrices this follows from the codimension calculation in Section~\ref{sec:clean}. It only requires that $m$ exceed the largest entry of the list, so all missing coefficients occur below the cutoff. Indeed $\lambda_n\le N+(n-1)a$.

For a general pole bound, multiply by $t^{2u}$ to make the list positive. The precision and the largest entry then increase by the same amount. This embeds the orbit isomorphically at precision $m+2u$ with determinant valuation $N+2nu$. The changes in the two terms of $T$ are both $n^2u$. In particular $T$ is independent of the pole bound. For example, with $n=1$, $N=1$ and $m=3$ the orbit is parametrized by the nonzero coefficient of $t$. Allowing a $t^{-1}$ term in the ambient space leaves that orbit one-dimensional.

On each equidimensional support in one determinant component with jet model $Z_m$ the dimension theory is $\dim Z_m-T(m,N)$. The shifts taking ordinary pullbacks to perverse-normalized and extraordinary transitions on the Betti atlas are $[T]$ and $[2T]$. In simplicial degree $j$ of the action groupoid use $T+j\dim D_b$ in place of $T$, since its atlas there is $Z_m\times D_b^j$. This is the Betti version of the inverse of the $!$-to-$*$ comparison of \cite[Appendix A, Lemma 103(iii) and \S A.7]{CY1}, in the conventions of \cite[\S2.3]{C}. For spherical supports take $T=0$ and keep the group terms in simplicial degree $j$. We use ordinary pullbacks in the Hodge model. In particular we introduce no Tate twist when increasing the matrix precision. The comparison with extraordinary pullback below takes place after Betti realization.

For the Betti comparison, let $K$ be the ordinary value on the atlas and let $\operatorname{pr}_j$ project the $j$th nerve term to this atlas. The extraordinary diagram of this Cartesian object has terms
\[
 \operatorname{pr}_j^!(K[2T])
    \simeq \operatorname{pr}_j^*K[2T+2j\dim D_b] .
\]
This is smooth purity with the complex orientation. For the face maps use its transitivity and equivariance, changing coordinates by the action for the face that moves the base point. Degeneracies and restriction of the group factors commute with the projection. Transitivity of $!$ for the composite projection therefore identifies their extraordinary pullbacks with the same formula on the smaller nerve. For instance, in passing from $J_b\rtimes R_{\rm rot}$ to $J_b$ the shift drops by $2j$ and the degree-zero value is unchanged. This uses no smoothness assumption on an inclusion of groups.

\subsection{Convolution on the actual input supports}\label{subsec:flags}

Consider an ordered list of spherical inputs at levels $b_1,\ldots,b_s$, optionally followed by a relative input at level $d$. In this construction $d$ denotes that level only. Put $B_i=\sum_{j<i}b_j$ and $B=\sum_i b_i$. Any output level $e\ge B$ in the spherical case or $e\ge B+d$ in the relative case is allowed. We construct a span
\begin{equation}\label{eq:span9}
 \prod_i\mathcal X_i \xleftarrow{\ \alpha\ } \mathcal Z
       \xrightarrow{\ \beta\ } \mathcal X_{\rm out}
\end{equation}
where the product on the left includes the optional relative input. The operation on sheaves is $\beta_!\alpha^*$ applied to the exterior product.

On the output atlas use the reduced incidence variety of chains of lattices starting at $L_0=O^n$ with
\[
 t^{b_i}L_{i-1}\subset L_i\subset t^{-b_i}L_{i-1}.
\]
In the spherical case $L_s$ is the output. In the relative case retain the output form $H\in M_e$ and impose
\begin{equation}\label{eq:inverse}
 H_{\rm in}=C_{g^{-1}}H=g^{-1}H(g^{-1})^*
      \ \in\ \Lambda_{-2d},\qquad
 |N-2l|\le 2nd,
 \quad gO^n=L_s,\quad l=\operatorname{val}\det g ,
\end{equation}
where $N=\operatorname{val}\det H$. This is a condition on a lift, independent of the lift and frame, as checked below. The input form is taken modulo $t^{m(d)}$. Each successive position is evaluated in the reduced space $S_{b_i}$, and the last input, if present, in the reduced $M_d$. The bound on valuations is a union of components. The pole condition is closed in the frame charts, hence closed by descent. A chain of bounded relative positions is projective, by successive closed conditions on finite Grassmannians. Thus forgetting the chain, or mapping it to its endpoint, is proper. Taking the quotient by the output group $D_e$ gives $\mathcal Z$ and the representable proper map $\beta$.

\subhead{Evaluation and its precision}
To evaluate a spherical input we frame $L_{i-1}$ and express $L_i$ in that frame. To evaluate the relative input we frame $L_s$. The three bounds needed to define a map of stacks are
\begin{equation}\label{eq:loss}
 k(e)\ge k(b_i)+2B_i,\qquad
 k(e)\ge k(d)+2B,\qquad m(e)\ge m(d)+2B ,
\end{equation}
with the last two used only for a relative input. They follow from \eqref{eq:level}. A lattice $L$ between $t^hO^n$ and $t^{-h}O^n$ has an $O/t^j$-frame torsor for $L/t^jL$, a subquotient of $t^{-h}O^n/t^{j+h}O^n$. Locally such a frame lifts to an $O$-basis. Indeed the universal lattice modulo a sufficiently deep fixed tail is a subbundle on each index component. Lift the basis vectors locally in these finite bundles and then as Laurent polynomials. Reduction modulo $t$ and Nakayama give a basis. The frame matrix $g$ and $g^{-1}$ have poles of order at most $h$. Inversion to any prescribed precision is regular on the chart by the invertible leading determinant coefficient.

An ambient congruence of order $k(e)$ acts trivially on this frame torsor if $k(e)\ge j+2h$, by conjugating it by $g$. This is why we control frames at the full target group order. Changing $H$ by $\Lambda_{m(e)}$ changes \eqref{eq:inverse} by $\Lambda_{m(e)-2B}$. Replacing the frame by $gu$ with $u\in G(O)$ preserves the pole condition, and once it holds, $u\equiv1\bmod t^{k(d)}$ fixes the input jet. These facts prove \eqref{eq:inverse} is well defined and give $\alpha$ by the frame torsors.

With rotation each frame torsor carries the action by substitution in its coefficients. The resulting semidirect product torsors have the same underlying rotation torsor, and \eqref{eq:inverse} respects the factor $z^{-2c}$.

\subhead{Relative dimension on a frame chart}
On a chain chart the map to the input form, keeping the flag coordinates, is locally an affine bundle with translation space
\begin{equation}\label{eq:tail}
 \begin{split}
 &C_g\Lambda_{m(d)}/\Lambda_{m(e)},\\
 &\dim=D(m(e))-D(m(d))-nl=T(m(e),N)-T(m(d),N-2l).
 \end{split}
\end{equation}
For existence of a section, lift the input jet by its truncated Laurent polynomial and apply $C_g$. Its pole order is at most $2d+2B$ and the new determinant valuation has absolute value at most $2n(d+B)$. The same bounds hold for all choices of the tail. The inclusion of the denominator in the numerator follows from \eqref{eq:loss}.

The relative index of $C_g$ on the lattice of skew forms is $nl$. Indeed units preserve $\Lambda_0$, and $\diag(t,1,\ldots,1)$ loses one coefficient on each of $n-1$ off-diagonal entries and one odd coefficient on the diagonal. Indices add under products and negate under inversion, so the elementary divisor theorem proves the formula. More explicitly the spaces in \eqref{eq:tail} are images of
\[
 \Lambda_{m(d)}/\Lambda_{m(e)+2B}
 \xrightarrow{\,C_g\,} \Lambda_{m(d)-2B}/\Lambda_{m(e)} .
\]
This map of vector bundles has constant rank on each index component of the reduced chart, so its images form a vector bundle.

Here is how \eqref{eq:tail} fixes the shift in the twisted product. Let $S$ be an equidimensional flag chart and $Y_0$ an equidimensional input support at precision $m(d)$, with indices fixed. Denote the corresponding part of the incidence variety by $Z$, and write $T_{\rm in}=T(m(d),N-2l)$ and $T_{\rm out}=T(m(e),N)$. Then
\[
 \dim Z-T_{\rm out}=\dim S+\dim Y_0-T_{\rm in}.
\]
Thus the product dimension function agrees with that computed in the output presentation, including the relative dimension of the projection. The spherical factor already carries its own shift, $[n-1]$ for $V$ and $[0]$ for a determinant translation. For $V$ the framed pullback to $Z$ over $Y_0$ has relative dimension $n-1+T_{\rm out}-T_{\rm in}$. This is precisely the shift after passing to perverse-normalized representatives.

In extraordinary transitions the matrix contribution is $2(T_{\rm out}-T_{\rm in})$. The group contributions were computed in Section~\ref{subsec:finite}. This verifies the convention for the twisted product and proper projection in \cite[\S2.5]{C} directly from the definition. Smooth relative dimensions add, as do the differences of $T$. The shift identifications agree under subdivision by transitivity of the complex orientation.

\subhead{Substitution of operations}
In a one-input operation from $b$ to $e\ge b$, the span is exactly \eqref{eq:transition}. With no inputs the spherical span is supported at $O^n$ and gives the constant unit there.

\begin{lemma}\label{lem:substitution}
For any ordered subdivision, the composite of the spans \eqref{eq:span9} is canonically the span for all the inputs at the specified output level. The identifications are compatible with further subdivision, with the empty spherical operation and with restriction along $\mathrm{pt}\to BR_{\rm rot}$.
\end{lemma}
The argument below describes the ordinary fiber products on reduced frame charts. Section~\ref{subsec:descent} checks smoothness of evaluation separately, so that the same diagrams compute the derived fiber products.
\begin{proof}
It suffices first to insert a single inner chain into one slot of an outer chain. The pullback of the inner proper map along evaluation in that slot is formed over its \emph{quotient stack}. On a frame chart for the slot the pullback therefore just fills in the missing lattices in the given frame. Indeed for an equivariant map $Z\to X$, the base change of $[Z/J]\to[X/J]$ to a test object $(P\to T,P\to X)$ is $(P\times_X Z)/J$. This formula avoids introducing an extra isomorphism group at the cut.

Conversely the full chain determines every omitted intermediate value. A spherical subchain with total level $h$ has endpoint between $t^h$ and $t^{-h}$ times its starting lattice. If the subchain ends with the relative input of level $d$, its intermediate form has pole bound $2(d+h)$ and absolute determinant valuation at most $2n(d+h)$. It therefore belongs to any allowed intermediate support. For the reverse implication, a tail error at that intermediate level $v$ is in $\Lambda_{m(v)}$. On pulling through the subchain it is in $\Lambda_{m(v)-2h}\subset\Lambda_{m(d)}$. Thus imposing the condition in two stages is equivalent to imposing \eqref{eq:inverse} on the whole chain.

For the torsors themselves let $g$ be a prefix frame and $h_0$ a subsequent frame of pole bound $h$ in both directions. A change $g\mapsto gu$ with $u\equiv1\bmod t^j$ changes $gh_0$ on the right by $h_0^{-1}uh_0\equiv1\bmod t^{j-2h}$. This suffices for all subsequent frame orders by \eqref{eq:loss} applied inside the slot. Ordinary changes of the intermediate basis cancel in $(gu)(u^{-1}h_0)$. Hence multiplication identifies the contracted frame torsors, including the input evaluations, since
\[
 C_{h_0^{-1}} C_{g^{-1}}H=C_{(gh_0)^{-1}}H .
\]
All comparisons just made are algebraic in the local frames and descend. On increasing a frame order one takes the associated torsor along the truncation homomorphism.

For an entire tree of subdivisions retain all the lattices once. The map to each partial chain forgets the intervening lattices and takes the indicated truncated product frames. Two successive forgetful maps give exactly that map for the composite. The isomorphisms on the input torsors agree by associativity of multiplication before truncation and the error estimate after truncation. Thus, for a nested sequence of operations, assigning this span to every consecutive composite gives the diagram of pullback squares defining a simplex in the category of correspondences. Deleting a stage or repeating a stage gives its face or degeneracy.

Inserting the unit repeats a lattice and its extra evaluation pulls the constant sheaf on $[\mathrm{pt}/D_v]$ back to the unit. For rotation, fixing the rotation torsor on the output fixes that on every input. Its trivialization pulls the full chain back to the unrotated one. This gives the same comparisons for the forgetful map.
\end{proof}

\subhead{Two changes of level} Let $\mathbf b\le\mathbf b'$ be two input lists of levels with matching types and let $e\le e'$ be admissible outputs for $\mathbf b$ and $\mathbf b'$, respectively. Write $\mathcal Z_{\mathbf b,e}$ for the corresponding span's middle stack, including the relative level in $\mathbf b$ when present. Then
\begin{equation}\label{eq:twochanges}
 \mathcal Z_{\mathbf b',e'}\mathop{\times}_{\prod_i\mathcal X_{b_i'}}
             \prod_i\mathcal X_{b_i'|b_i}
 \simeq \mathcal Z_{\mathbf b,e'}
 \simeq \mathcal X_{e'|e}\mathop{\times}_{\mathcal X_e}\mathcal Z_{\mathbf b,e}.
\end{equation}
On the left one cuts down the input supports. On the right one pulls back the old proper projection to a finer output jet on its old support. These are different base changes. Enlarging the output support alone need not pull the old projection back to the new one.

\subsection{Descending all operations at once}\label{subsec:descent}

We use the correspondence formalism of \cite[Theorem 4.1.1 and the correspondence construction following Definition 4.4.2]{Tu}. It gives a lax symmetric monoidal functor on finite type stack correspondences, linear over the coefficients at a point. The span \eqref{eq:span9} acts by pullback from the left and proper pushforward to the right. All stacks here have finite type atlases and schematic diagonal.

One may use the classical pullbacks in Lemma~\ref{lem:substitution} even in the derived correspondence formalism. In fact the evaluation leg is smooth. To check this, pull back to the product of the input atlases and trivialize the output torsor as well. With the input positions given, choose a frame of the initial lattice at the first requested order. It specifies the next lattice from the first input position. Then choose the requested frame of that lattice and continue. Each choice is a torsor under a smooth jet group. If a relative input is present, the remaining choice of output form is the affine bundle in \eqref{eq:tail}. With rotation there are also choices of trivializations of the common rotation torsor, which are smooth. These chart maps are regular by the finite subquotient description.

The tower just described is smooth over a product of reduced input spaces, so it is reduced. Its map into the raw incidence therefore factors through the reduction. Conversely the fiber product of the reduced chain atlas with the input atlases adds only smooth torsors of frames and is reduced as well. The two chart constructions are inverse on geometric points, hence inverse on these reduced varieties. Smoothness descends. This proves that pullbacks along evaluations are Tor-independent and, over reduced sources, reduced on smooth atlases. In particular it justifies the classical pullbacks in the substitution argument.

Reduction of the original incidence matters even for $n=1$. In the chart of lines spanned by $1+xt^{-1}$ modulo $t$, stability under $t$ gives the equation $x^2=0$.

\subhead{The category of operations}
We give the indexing explicitly. There are spherical and relative colors and a scalar color. In the rotated case the latter has space $BR_{\rm rot}$, and in the unrotated case it has space $\mathrm{pt}$. The following are the allowed operations.
\begin{itemize}
\item An ordered list of spherical colors, possibly empty, has spherical output. Appending one relative color gives relative output.
\item Any number of unordered scalar inputs may be included. A list of scalar inputs alone also admits scalar output by multiplication.
\end{itemize}
For an extra scalar input, append the projection to the rotation base to the left leg of \eqref{eq:span9}. For a scalar product use the diagonal and the identity. Substitution in these slots just repeats the same projection. In particular the scalar action on products is included with its commutativity constraints. Smoothness of the evaluation persists. On atlases each extra scalar input adds a trivialization of the same rotation torsor. For a purely scalar operation with $s>0$ inputs, the diagonal of $BR_{\rm rot}$ has fiber $R_{\rm rot}^{s-1}$ over a tuple of trivialized torsors. With zero inputs $BR_{\rm rot}$ is smooth over a point.

Let $\mathcal P$ have finite lists of colors as objects. An arrow assigns each input to an output and specifies an allowed operation on each fiber, including its order on the nonscalar entries. Composition substitutes the ordered lists. The symmetric monoidal structure is concatenation, with permutations of lists. An order on a fiber is part of the arrow, so this convention does not impose commutativity on convolution.

In $\mathcal P_f$ every nonscalar color also carries a nonnegative integer level. For each nonscalar output require its level to be at least the sum of the nonscalar input levels in its fiber. A purely scalar operation has no level condition. For a fixed arrow and fixed input and output levels there is at most one lift. Write $\pi:\mathcal P_f\to\mathcal P$ for the functor dropping levels.

Put $\mathcal E=D^b(\mathrm{MHS}_{\mathbb Q})$, for graded-polarizable rational mixed Hodge structures, and let $\mathcal D=\mathrm{Cat}^{\rm perf}(\mathcal E)$ be the category of small idempotent-complete stable categories with an exact $\mathcal E$-action. It is presentably symmetric monoidal, with tensor over $\mathcal E$ representing separately exact balanced functors \cite[\S3 and Corollary 4.25]{BGT}, \cite[Definition 4.3 and Propositions 4.5, 4.7]{HSS}.

Use the bounded constructible mixed Hodge categories on the indicated stacks. These operations preserve bounded constructibility. Check this on the atlases, where the proper legs are projective maps of finite-dimensional varieties and have finite cohomological amplitude, using \cite[Theorems 4.1.1 and 4.1.8]{Tu} for descent and constructibility. Since the bounded subcategories are full, all comparisons between these operations restrict as well.

The result is a strong symmetric monoidal functor
\[
 \mathcal F:\mathcal P_f\longrightarrow\mathcal D .
\]
Here is the passage from lax to strong in this statement. On a single output take the external product followed by $\beta_!\alpha^*$. The correspondence functor supplies the comparison for successive external products and pullbacks of spans. The linearity over constants is coherent by the projection formula, or by including additional factors $\operatorname{Spec}\C$ in every span.

Thus each operation factors through the relative tensor of its source categories. On lists we take the tensor of the categories, and on arrows the tensor of the operations on their fibers. This uses the universal property of the symmetric monoidal envelope \cite[Proposition 2.2.4.9]{HA}. Only exterior product into the category on a product of stacks is needed here. Lemma~\ref{lem:substitution} supplies the required compatible diagrams of spans in every simplicial degree.

We may take values in the arrow category of $\mathcal D$ with its pointwise tensor to include forgetting rotation. For an interval crossing the change of rotation base use the unrotated middle stack with evaluations followed by the maps to the rotated input stacks. This is the pullback of the rotated proper leg along the map on its output. The evaluations share one rotation torsor.

Explicitly, for a chain $x_0\to\cdots\to x_r$ in $[1]\times\mathcal P_f$ assign to $[i,j]$ the product, over the outputs of $x_j$, of the middle stacks for the composite fibers on $x_i$. On a singleton interval take the stack itself. Moving an endpoint forgets cuts or evaluates a subchain in its starting frame. The squares for splitting an interval are Cartesian by Lemma~\ref{lem:substitution}, also on intervals crossing the change of rotation. The isomorphisms for two successive endpoint moves agree with those for their composite by the frame calculation there. These are precisely the interval diagrams for a simplex of correspondences. Restriction and repetition of stages give faces and degeneracies. Taking products over disjoint lists commutes with this description.

\subhead{The common refinement argument}
The levels are auxiliary. We now forget them while retaining the comparisons for every subdivision.

\begin{lemma}\label{lem:lan}
The pointwise left Kan extension $\overline{\mathcal F}=\operatorname{Lan}_{\pi}\mathcal F$ is strong symmetric monoidal. On each color it is the filtered colimit for \eqref{eq:transition}. Its operation for any ordered list is computed on representatives by any admissible output level, with the comparisons of Lemma~\ref{lem:substitution}.
\end{lemma}
\begin{proof}
For a list $y$ let $I_y$ be the product of a copy of $\mathbb Z_{\ge0}$ for each nonscalar entry, with only level increases as arrows. Its inclusion into $(\pi\downarrow y)$ uses the identity of $y$. For any $(x,\alpha:\pi x\to y)$, the category of arrows from this object to the inclusion is the poset of possible target levels lifting $\alpha$. It has a least element, given by the sums of the input levels over the fibers of $\alpha$, including zero for an empty fiber. The inclusion is therefore final. Consequently
\begin{equation}\label{eq:lan}
 \overline{\mathcal F}(y)\simeq
 \operatorname*{colim}_{\lambda\in I_y}\mathcal F(y,\lambda).
\end{equation}

To see that these formulas compare all higher diagrams, equip the two functor categories with Day convolution. Lax symmetric monoidal functors are the commutative algebras for this convolution \cite[Proposition 2.12]{Gl}. Since $\pi$ is strong symmetric monoidal and $\mathcal D$ is presentably symmetric monoidal, ordinary left Kan extension is the symmetric monoidal left adjoint for Day convolution \cite[Corollary 3.8]{Ni}. On underlying functors this left adjoint is $\operatorname{Lan}_\pi$, by uniqueness of left adjoints to restriction. It gives $\overline{\mathcal F}$ its lax structure, including all higher constraints.

For lists $y,y'$ the structure map is induced on representatives by concatenation. It is an equivalence by \eqref{eq:lan}, since $I_{yy'}=I_y\times I_{y'}$ and tensor preserves colimits separately. The empty list has a single lift, so the unit map is an equivalence as well. For an arrow out of $y$, any allowed lift out of $(y,\lambda)$ gives its map into the target colimit by the comma-category formula. This proves the last assertion. The same proof works in the arrow category because tensors and colimits there are pointwise.
\end{proof}

For example, for three inputs of levels $b_1,b_2,b_3$ both minimal intermediate choices work at output level $b_1+b_2+b_3$. If the intermediate levels are increased to $v_{12}$ and $v_{23}$, an output level at least $\max(v_{12}+b_3,b_1+v_{23})$ compares both operations by \eqref{eq:twochanges}. The same geometric comparison is part of the functor before Kan extension. The lemma then controls the constraints for arbitrarily many inputs, including units.

\subsection{Hodge-valued morphisms and comparison with Betti sheaves}\label{subsec:compare}

We explain exactly which morphisms the colimits compute. Put $\mathcal V=\operatorname{Ind}\mathcal E$. At a finite stack $Z$ with structure map $p_Z$ take
\begin{equation}\label{eq:hodgeHom}
 [A,B]_Z=(p_Z)_*\mathrm{R}\mathcal{H}om_Z(A,B)\in\mathcal V.
\end{equation}
For $L\in\mathcal E$, mapping from $L$ into this object gives the space of maps $p_Z^*L\otimes A\to B$ in the Hodge category. The enriched Hom keeps the entire object \eqref{eq:hodgeHom}. For example, degree-zero maps from the Hodge unit into a pure structure of weight zero see only its Hodge classes. Betti realization needs its whole underlying vector space. By \cite[Theorem 4.1.8(5),(2)]{Tu}, for bounded constructible $A,B$ both the internal Hom and its pushforward are bounded below and cohomologically constructible. Proposition 4.2.6 of the same paper compares their rational realizations with the internal Hom and pushforward in Betti theory. This use of a nonrepresentable pushforward to a point is confined to that bounded-below range.

\subhead{Full faithfulness of the transitions}
The closed part of \eqref{eq:transition} is fully faithful by adjunction. For the precision change one first increases the acting group order and then adds the extra matrix coefficients. The latter map becomes an affine bundle on the atlas. For the former map the old atlas trivializes the old torsor, and its pullback is projection with fiber $BU$, for the unipotent kernel $U$.

The descent terms are products of the atlas with $U^j$. These powers are affine spaces as varieties. For a pulled back complex the adjunction units identify the resulting direct images with the constant cosimplicial diagram on the original complex. Smooth base change along the atlas and affine-space invariance thus give $A\simeq\rho_*\rho^*A$ \cite[Theorem 4.1.1]{Tu}. This can equally be checked by rational realization on the atlas in the bounded-below constructible range, where conservativity follows degree by degree. Testing on all $L\in\mathcal E$ proves full faithfulness for \eqref{eq:hodgeHom}.

In the filtered colimit of the small stable categories, maps between representatives are the filtered colimits of their mapping spaces. The action of $\mathcal E$ passes to the colimit since tensoring preserves colimits, and idempotent completion does not change maps between existing objects. Testing again on the compact constants shows that the enriched Hom of two words can be computed at any level containing representatives of both.

\subhead{The shifts on a common atlas}
We check the comparison with extraordinary pullback simultaneously in every simplicial degree. Fix the determinant indices. Write $g_i$ and $g_o$ for the dimensions of the input and output groups, including rotation where present. Put $T_i,T_o$ equal to the corrections \eqref{eq:shift9} on relative components and zero on spherical and scalar components. Let $\Delta=T_o-\sum_iT_i$, the rank in \eqref{eq:tail} for a relative output and zero otherwise.

Over the degree-$j$ term of the middle stack presented by its output group, trivialize every input torsor at each of the $j+1$ vertices. Let $p_j$ forget these choices and let $q_j$ map to the product of the input nerve terms of degree $j$. These maps are smooth, with relative dimensions
\[
 \dim p_j=(j+1)\sum_i g_i,\qquad
 \dim q_j=\Delta+\sum_i g_i+jg_o .
\]
For $q_j$, after fixing the input arrows, choose the frames and tail at vertex zero as in Section~\ref{subsec:descent} and choose the $j$ output arrows. The other trivializations are then determined by the prescribed input arrows. Each scalar input uses its own trivialization of the shared torsor. For an interval that forgets rotation the output arrows have no rotation coordinate, while the initial input trivializations still include it. Consequently
\begin{equation}\label{eq:nerve}
 \sum_i(T_i+jg_i)+\dim q_j-\dim p_j=T_o+jg_o .
\end{equation}
Smooth extraordinary pullback along $q_j$ and descent along $p_j$ therefore change twice the input corrections to twice the output correction. For example, in the scalar augmentation $\mathrm{pt}\to BR_{\rm rot}$ one has $\dim p_j=j+1$, $\dim q_j=1$. The incoming correction $j$ becomes $j+1-(j+1)=0$. Proper pushforward adds no shift. One copy of each dimension gives the perverse normalization. For successive operations retain all intermediate trivializations. Their dimensions cancel in \eqref{eq:nerve}, and the smooth orientations compose. This comparison is compatible with the interval diagrams above.

\subhead{Comparison on the loop quotient}
For the same system with Betti coefficients there is a comparison to the placid category described in \cite[Appendix A]{CY1} and \cite[\S2.3]{C}. At a fixed support pull back representatives on the simplicial atlas, then extend by zero to larger supports. For a pair from one level, in each simplicial degree the further precision maps are successive affine bundles adding matrix tails and jet coordinates on the group factors. The induced maps on the Hom complex of the pair are equivalences in each simplicial degree. On these scheme terms the pullbacks preserve constructible compacts, so the same Hom calculation works in the Ind-category of the filtered union.

Extension to a larger closed support remains fully faithful in the presentable colimit. Indeed its right adjoint is restriction by $i^!$ and $i^!i_*\simeq\operatorname{id}$, also after smooth descent. In the limit of right adjoints over the cofinal tail of larger supports the image of an object is its family of closed extensions. Evaluation back at the initial support recovers that object and is right adjoint to extension.

In particular the same pair is represented at the chosen level in every simplicial degree. Hence the map from the finite simplicial Hom diagram to the one in the placid presentation is a termwise equivalence. Taking totalizations proves the assertion on these Homs without exchanging a filtered colimit with an infinite totalization.

The comparison is compatible with the operations. For spherical terms we first divide out the right $K_0$ by the frame torsor $G(F)\to\Gr$ before taking the left quotient. On the atlas of an output support the bounded loop flag projection is the pullback of the finite projection. A loop frame induces the torsors used in \eqref{eq:loss}, and its evaluation on a descended input factors through $\alpha$. Restricting the larger atlas to the actual input conditions gives the left side of \eqref{eq:twochanges}. Proper base change gives the comparison of the operations, in every simplicial degree.

For a sequence of operations use the same full flag at each cut as in Lemma~\ref{lem:substitution}. The comparisons are the pullbacks of those diagrams, so pasting them also gives the comparison on their faces and degeneracies. This identifies the action on the words with the given Betti action. No assertion about descent of every object of an unbounded loop category to one finite level is used.

Finally rational-to-complex scalar extension commutes with these Betti Hom calculations. On each finite atlas term this follows from a finite triangulation adapted to the two constructible complexes. For an atlas of a quotient $[Z_0/D_b]$ the ordinary pullbacks to $Z_0\times D_b^j$ have cohomological amplitudes in fixed intervals $[a,a']$ and $[c,c']$, independent of $j$. Thus the Hom complexes are bounded below by $c-a'$. The fiber added at stage $j$ of the totalization tower is the normalized term shifted by $[-j]$, bounded below by $c-a'+j$. Every fixed degree stabilizes after finitely many stages. This proves the comparison also after totalization. The comparison maps come from realization and scalar extension themselves, hence commute with the preceding diagrams.

\subsection{Weights on the atlas and on the quotient}\label{subsec:weight}

Give $V$ weight $n-1$, $\det^{-1}$ weight zero, and $F_i$ weight $\delta_i=\delta(\lambda(d_i))$. Add the weights in a word to obtain $w(A)$. The scalar unit has weight zero. We use the convention that the shift $[s]$ of a pure complex of weight $w$ has weight $w+s$.

\begin{lemma}\label{lem:words}
For two words of the same color, with the same choice of rotation, one has
\begin{equation}\label{eq:purity}
 H^j[A,B]\quad\text{pure of weight}\quad j+w(B)-w(A).
\end{equation}
The same formula holds for the scalar unit. Before taking Hom, the ordinary degree-$a$ stalk of a word on a finite atlas is pure of weight $a+w(A)$.
\end{lemma}
\begin{proof}
\subhead{Purity before restriction}
The sign systems come from finite equivariant covers of the orbits and have type $(0,0)$. The compensating rotation preserves their characters. On a relative atlas use the perverse IC shifted by $[-T(m,N)]$, so that its open orbit shift is $\delta$ and its weight is $\delta$. The Hodge lift is equivariant since smooth pullbacks of the intermediate extension agree by the descent isomorphism on the open orbit. The cocycle extends uniquely from the open orbit. Increasing precision uses ordinary smooth pullback and preserves the weight.

Restrict the spherical inputs of the correspondence to the actual supports of the letters, by proper base change for their closed embeddings. The resulting flag base is smooth, an iterated projective bundle with a point step for each determinant translation. Locally in the frames, \eqref{eq:tail} makes the space over this base an affine bundle over the product of a flag chart and the input support. The input complexes there are the pullback of the initial IC and the shifted constant sheaf of the flag chart. Smooth pullback without shift preserves the weight of complexes. Thus the complex before proper projection has precisely the sum of the indicated weights.

This argument also works with any sign IC as initial object, as needed in Section~\ref{sec:graph}. For spherical words alone we have the shifted constant complex on the smooth convolution variety. Projective direct image preserves purity on the atlas \cite{Sa}, \cite[Theorems 15.1, 16.1 and \S23]{Schne}.

On this finite variety use the splitting of a pure complex into its shifted perverse cohomology. Each perverse cohomology object is equivariant since smooth pullback with relative shift is perverse exact. Its canonical strict supports are invariant under the connected acting group and hence are orbit closures. On the open orbit of each support the variation becomes constant on the group cover by the action isomorphism. Its fiber is a pure Hodge structure with an action of the finite component group. Splitting the finite action gives ICs with pure multiplicity structures, with the shifts and weights adding to the original weight. We use this splitting only to compute weights of restrictions on the atlas. None of its choices enters the operations on morphism complexes.

\subhead{Reduction to nilpotent orbit closures}
In both comparisons below fix an IC and use only the locus of exactly $n$ blocks in the closure of its nilpotent orbit, after positive translation. On this locus dominance prevents the largest block from growing and the smallest of the $n$ blocks from shrinking. The latter assertion follows by subtracting the sum of the largest $n-1$ parts from the fixed total. Thus the original upper and lower lattice bounds, or the lower bound for the skew form, impose no further condition there. We use the smooth maps for the positive locus after base change to this part of the closure. A projection from an arbitrarily bounded piece to the unrestricted $n$-block locus need not be smooth.

For skew forms choose a common even translation making all exponents positive. If the resulting valuation of the determinant is $N'$, take precision $M>2N'+2$ after translation as in Section~\ref{sec:clean}. This comparison takes place on varieties and the translation need not preserve rotation. On the closure of the orbit defining a relative IC the two smooth maps of that comparison identify it, up to smooth shifts, with an orthogonal nilpotent IC. Here positivity is closed, and the locus with exactly $n$ blocks is open in the relevant nilpotent closure. The maps identify the open orbit data by the primitive multiplicity spaces. Smooth maps are open, so preimages of the closures are the closures of these preimages. For a very even partition use the two connected special orthogonal orbits separately.

For the spherical case translate all lattices into $tO^n$. Framing $W=O^n/L$ gives a nilpotent $A$ with $n$ blocks and $n$ vectors $u_j$ forming a basis modulo $AW$. This gives an open family of generators over the specified part of the nilpotent closure. The inverse takes the kernel of $O^n\to W$, $(f_j)\mapsto\sum_j f_j(A)u_j$. The frame projection and the map forgetting the generators are smooth, giving the ordinary nilpotent comparison. In both cases smooth shifts change cohomological degrees and weights by the same correction.

\subhead{Stalks on a nilpotent closure}
Let $e$ be a point of the closure in a Lie algebra $\mathfrak l$ with connected group $L$. Choose a triple $(e,h,f)$, with the zero triple at zero, and a cocharacter $\lambda$ integrating $h$. The slice $e+\ker\operatorname{ad}f$ is transverse at $e$ by the $\mathfrak{sl}_2$ decomposition of $\mathfrak l$. It contracts to $e$ under
\[
   v\longmapsto z^2\operatorname{Ad}(\lambda(z)^{-1})v ,
\]
since the weights of $h$ on $\ker\operatorname{ad}f$ are nonpositive. The group action map from $L$ times the slice to $\mathfrak l$ is smooth at $(1,e)$. Its smooth locus at the identity is invariant under this contraction for $z\ne0$, so the map is smooth everywhere by equivariance. Base change to the closure and ordinary smooth pullback show that the restriction of the IC to the slice is pure with its original weight. Indeed after product with $L$ this restriction pulls back to the action pullback by equivariance, and purity can be checked after a smooth surjection.

The contraction preserves the local systems. For a point $x_0$ on the top orbit take its cocharacter $\lambda_0$ in the same way. On the cover $L/Z_L(x_0)^\circ$ the lift sends the class of $g$ to that of $\lambda(z)^{-1}g\lambda_0(z)$. The right-hand cocharacter normalizes the centralizer and acts trivially on its components by connectedness. The resulting equivariance extends to the IC.

On the punctured intersection of the slice with the closure, the positive real action gives a product of a link with a positive ray. In coordinates centered at $e$ all the scaling weights are positive, so every such ray meets a small sphere exactly once. The sheaf is constant along the ray. Restriction from the full slice to a sufficiently small contracting ball is therefore an isomorphism on cohomology, by excision on the common collar. Passing to the stalk identifies ordinary cohomology with the stalk at $e$.

This identification is the realization of the algebraic restriction map from derived global sections to the point. Direct image to a point gives the lower weight bound and ordinary restriction gives the upper bound \cite[\S23, following Definition 23.2]{Schne}. They coincide, proving the claimed stalk purity.

\subhead{From orbits to Hom}
Write $i:O'\hookrightarrow Z_0$ for an orbit in the atlas, $x$ a point of $O'$ and $p=\dim O'$. Duality gives
\[
 \mathcal H^b(x^*i^! B)
  \simeq \big(\mathcal H^{-b-2p}(x^*i^*\mathbb D_{Z_0}B)\big)^\vee(p).
\]
The same stalk proof applies to $\mathbb D_{Z_0}B$ of weight $-w(B)$, since duality takes the IC summands to ICs of the dual variations with the corresponding shifts and Tate twists. The right hand side therefore has weight $b+2p+w(B)-2p=b+w(B)$. Smooth base change to the atlas computes the orbit !-restriction in the quotient, since the relative shifts and twists on the two sides cancel.

Filter \eqref{eq:hodgeHom} by the finite orbit stratification using the open-closed triangles. Each piece is the Hom from $i^*A$ to $i^!B$ on the classifying stack of a stabilizer $H$. Apply the finite standard truncations in both arguments \cite[Proposition 4.1.6]{Tu}. In the standard heart on $BH$ this is descent of Hodge structures with $\pi_0 H$-action. Indeed maps of the two constant variations on $H$ are constant on each connected component, and the heart has no negative Ext. Apply descent to the finite \'etale torsor $BH^\circ\to BH$ and average over $\pi_0H$ in rational Hodge structures. By the projection formula the terms in total degree $j=b-a+l$ are
\[
 \Big(H^l(BH^\circ)\otimes
       \mathcal H^a(x^*i^*A)^\vee\otimes\mathcal H^b(x^*i^!B)\Big)^{\pi_0 H}.
\]
The connected classifying stack has pure cohomology of weight $l$ in degree $l$. Indeed the unipotent radical has no effect, and restriction to a maximal torus is an injection on rational cohomology by the Weyl invariant description and is a morphism of Hodge structures. The torus calculation follows by products of finite projective-space approximations. This also proves the scalar assertion for $BR_{\rm rot}$.

Each displayed term has weight $l-a+b+w(B)-w(A)$. There are only finitely many filtration pieces in each fixed degree. Subquotients and extensions of this one weight preserve it, proving \eqref{eq:purity}. In particular, differentials between successive total degrees would have to connect pure structures of different weights. Such morphisms vanish.
\end{proof}

\subsection{The enriched diagram on the word labels}\label{subsec:enrich}

We now justify passing from the diagram of categories to a diagram on its internal Homs. In particular, the composition, action and interchange maps have to belong to the same enrichment before any use of weights.

Take spaces of objects using the lax symmetric monoidal functor $\operatorname{Map}_{\mathcal D}(\mathcal E,-)$, which gives the maximal subgroupoid by evaluation at the unit. Mark the word objects in each color of $\overline{\mathcal F}$ and just the unit for the scalar color. Use the images of the rotated markings for the unrotated ones.

These markings carry the concatenation identifications coherently. Indeed the spherical and relative lists are the free monoid on the letters and the free left module on the seeds, as discrete spaces with their ordered operations. The corresponding maps to the spaces of objects are obtained by evaluating these free operations on the chosen generators. In the free colored algebra there are no scalar generators. Only the nullary scalar operation contributes a scalar label. On a tuple of generators every slot is nonscalar, so a permutation preserving its order is trivial. Thus even repeated letters give discrete labels. The scalar marking uses the unit constraints. This prescription includes all the identifications for composite words and empty words.

Let $\mathcal C$ be the small thick subcategory generated by $T\otimes A$ for $T\in\mathcal E$ and the markings $A$ of one color. The operations restrict to these subcategories by multilinearity and exactness in each argument. Pass to the formal completion $\mathcal N=\operatorname{Ind}\mathcal C$. It is a presentable $\mathcal V$-module. The separate continuous extensions carry the same operations, by the symmetric monoidal Ind construction and \cite[Proposition 4.5]{HSS}. For two markings its internal Hom is given by \eqref{eq:hodgeHom}. To see this, test on the compact constants $T\in\mathcal E$ and use the full faithfulness of the transitions. This construction makes no compactness assertion for an object in the unrestricted sheaf category of a stack.

Here are the hypotheses for the marked-module description of enriched categories \cite[Theorems 5.5 and 6.37, Corollaries 8.9--8.10]{RZ}. A marking $A$ is $\mathcal V$-atomic, meaning that its internal Hom functor $[A,-]$ is colimit preserving and $\mathcal V$-linear. Indeed, testing the comparison for direct sums on mapping spectra from $T\in\mathcal E$ reduces it to compactness of $T\otimes A$ in $\mathcal N$. Exactness then gives all colimits. The comparison
\[
 T\otimes[A,B]\longrightarrow[A,T\otimes B]
\]
is an equivalence for dualizable $T\in\mathcal E$ by adjunction, hence for all $T\in\mathcal V$ by colimits. The markings generate under colimits and the $\mathcal V$-action by construction.

The cited results now identify the marked modules with enriched presheaf categories on their discrete markings. They give a fully faithful monoidal description, also for varying sets of labels. Thus the multilinear functors preserving the markings, with their coherences from Lemma~\ref{lem:lan}, give an actual diagram of enriched categories and enriched operations. For example, the map on Hom objects for an operation is adjoint to applying the operation to the evaluation maps of its inputs. We next verify that this gives the geometric map on realization. In particular, even if two labels become isomorphic after realization, we keep the two points of the marking distinct. This lets us adjust their weights separately.

The rational realization on finite stacks respects the correspondence operations by \cite[Proposition 4.2.6 and its proof]{Tu}. It extends to the colimits by \eqref{eq:lan}.

For the Betti target perform the same construction with $\Perf(\C)$, the thick subcategory generated by the realized markings, and its formal Ind-category. The compactness and generation checks just given apply to this target. Realization sends the Hodge generators into that thick subcategory and gives a map of marked modules after Ind-extension. Its coefficient functor is the colimit-preserving tensor functor $\mathcal V\to D(\C)$ given by rational realization and scalar extension. By \cite[Propositions 6.18, 6.34, Theorem 6.37 and Observation 8.14]{RZ}, the comparison after extension of coefficients acts on products of markings by the tensor product of the respective Hom maps. On one pair the map is
\[
 \operatorname{rat}([A,B]_Z)\otimes_{\mathbb Q}\C
       \longrightarrow \mathrm{R}\Hom_{\rm Betti}(A_{\rm B},B_{\rm B}).
\]
Indeed, for a compact constant $T$ mapping to $[A,B]_Z$, the induced map is adjoint to realization of $p_Z^*T\otimes A\to B$. The natural family of all such maps determines the comparison, since the source is the colimit of the realized compact constants over $[A,B]_Z$. Section~\ref{subsec:compare} shows it is an equivalence. The markings themselves are unchanged. This argument compares the marked categories. We have no need to identify the unrestricted Hodge and Betti categories after extension of scalars.

\subsection{Passage to cohomology}\label{subsec:diagonal}

\begin{proof}[Proof of Theorem~\ref{thm:formal}]
Use the complex tensor splitting of Deligne \cite[Lemma 3.3]{CH}, grouping $I^{p,q}$ by $p+q$. It is exact by strictness and functoriality. This gives, by bounded derived extension and then Ind-extension, a symmetric monoidal functor
\[
 \mathcal V\longrightarrow \mathrm{Gr}^{\mathbb Z}(D(\C)).
\]
The direct sum over weights is the underlying complex realization and the splitting commutes with cohomology. The weight grading contributes no sign to the symmetry. Only the cohomological grading contributes a Koszul sign.

\subhead{Changing the markings}
We reindex all the Hom objects by one operation on the marked modules. Extend their coefficients by the splitting functor above. Write $L_s$ for the line of weight $s$ in degree zero. In each of the resulting modules change the marking $A$ to $L_{-w(A)}\otimes A$. Tensoring by an invertible line preserves atomicity. The new markings still generate, since tensoring with the inverse recovers each old marking. The internal Hom from the new marking of $A$ to that of $B$ is
\begin{equation}\label{eq:reindex}
 L_{w(A)}\otimes [A,B]_{\rm split}\otimes L_{-w(B)} .
\end{equation}
The lines with their standard bases give a symmetric monoidal functor from the discrete group $(\mathbb Z,+)$ to the invertible objects of the coefficient category. The assignment $A\mapsto-w(A)$ takes every operation on labels to addition, including the nullary operation. For a multilinear operation $\Phi$ its balancing over the coefficients identifies
\[
 \Phi((L_{-w(A_i)}\otimes A_i)_i)
 \simeq L_{-\sum_i w(A_i)}\otimes\Phi((A_i)_i).
\]
These are the structure equivalences of the module action and the line functor. They commute with substitution and permutation by their monoidal axioms. The scalar label has weight zero and forgetting rotation preserves the weights. Thus the construction gives a new diagram of marked modules. Its enriched diagram has \eqref{eq:reindex} as its Hom objects. In composition the two intermediate lines pair by evaluation. Forgetting weights trivializes the line functor by the chosen bases, so it recovers the original realized diagram coherently.

\subhead{The diagonal subcategory}

By Lemma~\ref{lem:words}, weight $v$ in \eqref{eq:reindex} has cohomology only in degree $v$. The full subcategory of such weight-graded complexes is closed under tensor products. Its mapping spaces are discrete. In each weight they are maps between vector spaces in the same degree, and products of discrete spaces remain discrete. Taking cohomology separately in these degrees gives a symmetric monoidal equivalence to graded vector spaces with the cohomological sign rule. Its inverse places each weight in its indicated degree with zero differential. The same statement holds for all finite tensor products occurring in structural maps.

Here the passage to the diagonal subcategory is made on enriched categories, after the change of markings. By \cite[Corollaries 10.14--10.15]{RZ} we may use the description by categorical algebras with a specified object space. For each set of labels these are diagrams on strings of labels. Postcomposition with the inclusion of a full monoidal subcategory of coefficients is fully faithful on such diagrams, with image detected on the one-edge strings. Indeed the values on strings are lists of their edge values, and the multimorphism spaces between such lists are unchanged. This also applies over a map of label sets by pulling back the target diagram.

Tensor products of these enriched categories have products of label sets and tensor products of Hom objects \cite[\S8]{RZ}. Thus the entire diagram, with every structural map, lies in this full subcategory. This step requires no assertion that the inclusion of diagonal complexes preserves arbitrary colimits.

Apply the cohomology equivalence there and forget the extra grading. The operations with scalar slots give the balanced action on every Hom, since either input of a product and its output use the same projection to $BR_{\rm rot}$. The scalar endomorphism algebra becomes $H^*(BR_{\rm rot})=\C[u]$ with its graded multiplication, and forgetting rotation gives $u\mapsto0$. Together with Section~\ref{subsec:enrich} this proves simultaneous formality. The equivalence preserves the cohomology classes defining $\mathsf{Y}$ and $\h=-2u$. More precisely, the forgetful map and the scalar augmentation induce
\[
 \mathrm{R}\Hom_{\rm rot}(A,B)\otimes^{\mathbf L}_{\C[u]}\C
       \longrightarrow \mathrm{R}\Hom_{\rm unrot}(A,B).
\]
For words this is an equivalence by the freeness and reduction calculation of Sections~\ref{sec:moment}--\ref{sec:spherical}. This conclusion extends to the perfect hulls by exactness and retracts in both variables. The same extension applies to the action and its coherences. Restriction along the enriched Yoneda inclusions is fully faithful on separately exact functors out of the perfect hulls, by their universal property applied one variable at a time.
\end{proof}

\section{The rotation parameter and the character twist}\label{sec:rotation}

The classical identification cannot by itself determine the character $\chi_i'$ in Proposition~\ref{p:algebra}. We first verify the normalization on the spherical generator, since an undetected central translation there would change the conclusion.

\begin{lemma}\label{lem:Chev}
With the convention $\h=-\eta$, inverse transpose on the spherical correspondence induces $x\mapsto -x^{\mathsf T}$ on the moment generators of $D_\h$, up to an inner automorphism of the dual group. It fixes $\h$.
\end{lemma}
\begin{proof}
Write $y^+$ for $c_1(O^n/L)$ on the positive minuscule orbit and $y^-$ for $c_1(L/O^n)$ on the negative one. Inverse transpose identifies the latter quotient with the dual of the former tensored with the weight line $t^{-1}\C$. This follows by evaluating the pairing modulo $O$ and taking the coefficient of $t^{-1}$. Thus
\begin{equation}\label{eq:Chern}
 C(y^+)=-y^-+\h.
\end{equation}
The induced tensor automorphism on the ordinary representation category is contragredience on the defining root datum, hence inverse transpose up to an inner choice. One can also characterize it by the fact that the standard object goes to its dual and that the ordinary representation flip is preserved, since the symmetric and alternating summands are taken to the corresponding duals.

Keep the scalar $b$ arbitrary in $\mathsf{Y}=y^++b\h$ for the moment. Put $\mathsf{Y}^\vee=\sum d\rho_{V^*}(E_{ab})\otimes\mu_{\bfone}(E_{ba})$. On the coevaluation $\bfone\to V\star V^*$ the two quotient lines in the positive-then-negative modification coincide, as both are $O^n/L_1$. This remains true for the action on the supported map by the projection formula. In the algebraic model the outer $\mathsf{Y}$ acts on the coevaluation by the negative of the inner $\mathsf{Y}^\vee$, plus $\h\Omega_{V,V^*}$. The split Casimir on the invariant line acts by $-n$, directly from the matrix units. Consequently
\[
 (1\star (y^-+b\h))\,{\rm coev}
  =(1\star(-\mathsf{Y}^\vee-n\h))\,{\rm coev}.
\]
Rigidity identifies maps out of this coevaluation with endomorphisms of $V^*$, giving $\mathsf{Y}^\vee=-y^--(n+b)\h$. Comparison with \eqref{eq:Chern} gives $C(\mathsf{Y})=\mathsf{Y}^\vee$ precisely when $1+b=-n-b$. This is $b=-(n+1)/2$, the shift in \eqref{eq:Y}. In the standard dual bases the coefficients of $\mathsf{Y}^\vee$ are the entries corresponding to negative transpose, proving the claim.
\end{proof}

We can check the choice of coordinates without using the duality calculation. This check also determines the full map on the center in the rotated setting. The original formulation of \cite[\S2]{BF} takes the group to be semisimple. For $\GL_n$ the trace coordinate has to be fixed as well. We use the Harish-Chandra normalization with the usual half sum of positive roots.

\begin{lemma}\label{lem:HC}
Write $c_j^R$ for the action on the right of the $j$th universal Chern class of the unit. Under Proposition~\ref{p:spherical} its specialization at $\h=1$ acts on a highest weight representation of highest weight $\lambda$ by
\[
 e_j(\lambda_1+\rho_1,\ldots,\lambda_n+\rho_n),
 \qquad \rho_i=(n+1-2i)/2 .
\]
In particular $\mu_{\bfone}(I)=c_1$ including the rotation terms. The free-object comparison is unique on graded morphisms with the prescribed tensor identifications, parameter and trace coordinate.
\end{lemma}
\begin{proof}
On the first minuscule orbit the bundle $L_1/tL_1$ contains the line $tL_0/tL_1$ of first Chern class $y^++\eta=y^+-\h$. Consequently
\[
 \sum_{j=0}^n (-1)^j c_j^R (y^+-\h)^{n-j}=0,\qquad c_0^R=1.
\]
The superscript matters here. The final frame gives the right action in \eqref{eq:matrix}. The polynomial on the left uses the bundle of that frame, even with rotation. Specialize the Rees algebra of graded morphisms at $\h=1$ and apply its coefficient matrices to $V\otimes L_\lambda$ where $\lambda$ is any strictly dominant integral weight and $L_\lambda$ the simple module. The matrix $y^+-\h$ is then $\Omega_{V,L_\lambda}+\frac{n-1}{2}\operatorname{id}$. The tensor product contains all $n$ summands of highest weight $\lambda+\epsilon_i$, each once, by the one-box rule (or by multiplying the Weyl numerator by $\sum_i e^{\epsilon_i}$).

The quadratic Casimir $\sum E_{ab}E_{ba}$ acts at weight $\nu$ by $\sum_i\nu_i(\nu_i+n+1-2i)$, by commuting the raising operators past the lowering operators on a highest weight vector. Taking half the difference of the three Casimirs gives $\lambda_i+1-i$ for the split Casimir on the $i$th summand. Thus the displayed monic polynomial has the $n$ distinct roots $\lambda_i+\rho_i$.

These weights are Zariski dense. The central character polynomial determines a central element here. Indeed its highest part is restriction of the PBW symbol to the diagonal, by triangular decomposition, and any invariant symbol vanishing on the diagonal vanishes on the dense regular semisimple locus. This proves the character formula and recovers the homogeneous version by Rees lifting. In particular $\sum\rho_i=0$ gives the exact trace statement.

Finally another comparison preserving the stated data gives another generating matrix with \eqref{eq:transport}. By Lemma~\ref{lem:quantum} the difference defines an equivariant linear map from $\g$ to the degree-two center of $\U_\h(\g)$. This center is spanned by $\h$ and the scalar Lie generator. Such a map factors through the trace, and its value on $I$ is zero. The generating matrices thus agree, and Proposition~\ref{p:spherical} gives agreement on graded morphisms. The enhancement we use is the simultaneous one of Theorem~\ref{thm:formal}. This uniqueness assertion concerns the graded free objects, without a claim of uniqueness of arbitrary dg enhancements.
\end{proof}

For $n=1$, $\mathsf{Y}=y^+-\h$ is exactly the right equivariant coordinate. There is also a direct check that $\mu_{F_i}(I)=0$ on every relative seed. The stabilizer in \eqref{eq:stab} has zero infinitesimal trace, and the compensating rotation has trace weight $\sum_b (c-b)m_b=0$.

We adapt Chen's Chevalley-involution argument
\cite[\S5.1, equations (5.2)--(5.5)]{C}.
The need to correct the lift by a moment-map-preserving
automorphism already occurs for split $\GL_2$
\cite[\S5.3, proof of Lemma 5.4(2), equation (5.10)]{C}.
For equal blocks we realize the correction using the
sign local system attached to the leading coefficient
of the determinant.

\begin{prop}\label{p:twist}
All the stabilizer characters $\chi_i'$ vanish with the normalization of Lemma~\ref{lem:Chev}.
\end{prop}
\begin{proof}
The automorphism $C:g\mapsto g^{-\mathsf T}$ commutes with $\theta_0$. It sends the skew coordinate to $t^{2c}H^{-\mathsf T}$ because $J^{\mathsf T}J=1$. It commutes with the corrected double rotation and reverses the centered staircase and its signs. We describe a second symmetry which can exchange the two sign choices while fixing the spherical action.

For a determinant valuation component let $a(H)$ be the first nonzero coefficient of $\det H$. Use the sign line of the cover $v^2=a(H)$. If $\det g$ has valuation $l$ and leading coefficient $b$, then
\[
 a(gHg^*)=(-1)^l b^2a(H).
\]
Multiplication on $v$ by $\sqrt{-1}^{\,l} b$ lifts the action multiplicatively. Rotation by $z$ acts on $v$ by $z^{\operatorname{val}(\det H)-nc}$. The exponent changes by $2l$ under $g$ and the leading coefficient of $\det(g(z^2t))$ gains the same factor $z^{2l}$. This checks the semidirect product law. The lift is defined on every bounded correspondence. By the projection formula tensoring with the line commutes with the entire spherical action, including the tautological operator and all graded morphisms. At a stabilizer it multiplies all odd-level determinant characters, as the symplectic factors have determinant one.

Compose inverse transpose with this tensor operation if reversal changes the sign label. The resulting symmetry fixes $F_i$ up to isomorphism. It induces a Chevalley-equivariant automorphism of the internal algebra intertwining the moment maps, by Lemma~\ref{lem:Chev} and the explicit construction of the action. Any scalar ambiguity in the isomorphism of the seed cancels in endomorphisms.

For unequal factors the quotient $N_{\G}(K)/K$ is trivial. Thus on $X$ the symmetry is the ordinary inverse-transpose map in an appropriate block basis. For equal factors that quotient has order two. The sign tensor operation already fixes the seed in this case and exchanges the two summands of $V\star F_i$ arising from the two characters on the symmetric plane. It therefore takes the universal projection to its complement on $A^0=\OO(X)$ and preserves the moment map. Composing if needed selects the Chevalley lift fixing the base coset.

For $x\in\mathfrak k$ the moment operator at $\h=1$ has vector-field symbol vanishing at the base coset $o$. Its class there in the order-one left function-module fiber is the scalar $\chi_i'(x)$, by the vertical quotient construction in Criterion~\ref{thm:rigid}. The chosen symmetry gives $\chi_i'(-x^{\mathsf T})=\chi_i'(x)$. Every character of the block diagonal Lie algebra is a linear combination of the two traces, with a zero factor omitted. The equality forces every such trace coefficient to vanish.
\end{proof}

\section{Passage to the full categories}\label{sec:cat}

We explain how the algebra and its action determine the stable categories. Write $\mathcal A$ for one of the internal algebras after the preceding calculations, with its moment map $\mu$. A weakly equivariant right module $N$ means a dg right module with rational compatible group action. The formula
\begin{equation}\label{eq:act}
 x_L m=\h\,d\rho_N(x)m+m\mu(x)
\end{equation}
defines a commuting left $\U_\h(\g)$-action. The Leibniz rule and $[\mu(x),a]=\h x(a)$ give right-linearity, and the Lie relation follows by expansion. In the unrotated category the formula is ordinary multiplication by the moment image. This choice of right modules specifies the side of every tensor product below.

\begin{lemma}\label{lem:Morita}
On the perfect hull of a seed, the equivalence with weakly equivariant perfect right modules over $\mathcal A$ carries the spherical action to the tensor product defined by \eqref{eq:act}.
\end{lemma}
\begin{proof}
On a word $U\star F_i$ take the free object $U\otimes\mathcal A$. The Hom comparison \eqref{eq:matrix} is the Hom of these free objects, since the dual group is reductive and equivariant Hom from a finite free object is computed by ordinary invariants. Matrix multiplication gives composition. On objects, acting by the free spherical object $T\otimes\U_\h(\g)$ gives $T\otimes U\otimes\mathcal A$.

On morphisms, representation intertwiners act on their tensor factors. The generating matrix $\mathsf{Y}$ acts by \eqref{eq:transport}, exactly the left action \eqref{eq:act} on a free module. Proposition~\ref{p:spherical} gives all spherical morphisms, and the commutator calculation gives compatibility with every module morphism. These formulas are associative on free objects by the tensor-product rule for infinitesimal group actions.

Theorem~\ref{thm:formal} supplies the simultaneous dg comparison with this graded calculation. Passing to finite shifts, cones and summands extends the comparison, including its action, by the universal property of the perfect hull. The free equivariant objects with finite representation factors generate the perfect category. They are compact, and together detect zero in the category of all weak modules because taking invariants of a rational representation is exact and the finite-dimensional irreducibles detect all nonzero cohomology.

For the converse on weak right modules, take a resolution by successive attachments of the equivariant free generators. Such a resolution exists by the generating property, or by resolving cycles and then killing kernel classes. The equivariant Hom complex from it is a retract of the ordinary module Hom complex, naturally in the target among equivariant maps. For a free term the retraction onto invariants is the Reynolds projection on each finite-generator Hom, using the product of the projections for a direct sum of generators.

The projection commutes with precomposition by the differential. Indeed the image of any finite generator space in a sum uses just finitely many summands, and on these the map is equivariant between rational representations. This gives the retraction also on the whole resolution. Thus an object perfect after forgetting equivariance is compact, by commutation of ordinary derived Hom with direct sums and passage to this retract. This identifies the two conventions for perfect objects.
\end{proof}

\subhead{The homogeneous space description}
For completeness we check the identification with the second category on the right in \eqref{eq:aimrot}. Let $X=\G/K$, $K=K_{p,q}$, and $\mathcal A=D_\h(X)$. By affineness and equivariant descent a weak module as a function module is the sheaf of sections of the bundle associated to its fiber at $o$. The operator $x_L$ is linear over functions and so descends to a $\g$-action in Rees form on the fiber. For $v\in\mathfrak k$ it restricts to $\h\,d\rho_K(v)$. Indeed, in local coordinates a vector field vanishing at $o$ is $\sum f_j\partial_j$ with $f_j(o)=0$. Right multiplication by its moment operator on the fiber contributes $-\h\sum\partial_j f_j(o)$ after commuting the functions to the right. This trace vanishes since $\g/\mathfrak k$ is the sum of two mutually dual off-diagonal representations.

Conversely, from a $(\U_\h(\g),K)$-module $L$ with the displayed infinitesimal condition, form the associated bundle. Define a function-linear left action of $x$ on the fiber over $gK$ by the action of $\operatorname{Ad}(g^{-1})x$ on $L$, transported by $g$. Subtract $\h$ times the group derivative in \eqref{eq:act} to get right multiplication by the moment generators. The Lie and function commutators follow from equivariance of the left action.

To check the vertical relations, for a section $\sum f_jx_j$ of the isotropy bundle, commute the $f_j$ to the right. The sum of the derivative terms on functions is zero by the anchor relation. Indeed let $X_j$ denote the vector field by which $x_j$ acts on functions. At a point $a$ differentiate the zero vector field $\sum f_jX_j$ and take its trace in local coordinates. This gives
\[
  \sum_j X_j(f_j)(a)=-\operatorname{tr}\!\left(\sum_j f_j(a)\,dX_j(a)\right)=0 .
\]
The sum inside the trace is the linearization of the single stabilizer field with coefficients frozen at $a$. Its trace vanishes by the duality of the two off-diagonal spaces. Thus the extra term from commuting functions to the right vanishes. The fiber condition on $L$ kills the remaining vertical action. The local presentation of Step 1 of Criterion~\ref{thm:rigid} thus gives a right $D_\h$-module. These operations are inverse on complexes and respect the tensor action. For a free Harish-Chandra bimodule $U\otimes\U_\h(\g)$ both procedures give $U|_K\otimes L$ with the sum of the two infinitesimal actions, the first scaled by $\h$. A matrix of right module maps acts through the descended left moment operators. This suffices on the perfect hull by exactness.

Here are details about perfectness. Under descent the free generators become the induced objects
\[
 \U_\h(\g)\otimes_{\U_\h(\mathfrak k)}
           (\tau\otimes\C[\h]),\qquad x|_\tau=\h\,d\tau(x),
\]
with $\tau$ a restriction of a finite-dimensional $\G$-module. The map from the induced object sends its generators to the order-zero fiber. Filter both sides by operator order over $\C[\h]$. Their PBW symbol modules are both $\Sym(\g/\mathfrak k)\otimes\tau\otimes\C[\h]$ and this map is the identity on them, proving the identification. All finite $K$-types occur as direct summands of such restrictions by reductivity. These induced objects are perfect over $\U_\h(\g)$ by the finite homogenized Chevalley--Eilenberg resolution in the $\mathfrak k$-directions, exact by its PBW filtration.

For the converse, let a compatible module be perfect after forgetting $K$. It is bounded below and its derived reduction at $\h=0$ has finitely generated cohomology over $\Sym\g$, annihilated by $\mathfrak k$. Indeed derived reduction can be computed on a resolution by the displayed induced objects, which are $\h$-free. Thus the reduction is perfect over the polynomial ring $\Sym(\g/\mathfrak k)$.

To see explicitly that this detects generation, resolve from the lowest nonzero cohomological degree as follows. If the lowest degree is $a$, use $\tau=H^a$ of the current object and the induction adjunction to map the corresponding induced object shifted by $[-a]$ to it, inducing the identity in degree $a$. Such a lift exists since $K$ is reductive. Take the cone and repeat. The lower bound increases strictly at each stage, since the map in degree $a$ is an isomorphism and the unshifted generators have no degree-one part.

Each new generator has differential in the positive-degree part of the preceding induced objects, as its degree plus one exceeds all earlier generator degrees. The resulting increasing semi-free resolution computes derived reduction and then the fiber at the origin of $\Sym(\g/\mathfrak k)$. That last complex has zero differential and one copy of each generating $K$-space. Its total dimension is finite by perfectness over the polynomial ring. Hence only finitely many generators occur. This proves agreement of the two perfectness conventions.

The same argument applies to the spherical bimodule convention of \cite[\S2.7]{C}. For the pair $(\G\times\G,\G_{\rm diag})$, let the second Lie algebra act by minus right multiplication. The diagonal condition is exactly the left-minus-right relation in \eqref{eq:act}. An induced object from a diagonal type $\tau$ is the free right module $\tau\otimes\U_\h(\g)$ with this left action, by PBW. The finite relative resolution and the reduction argument above apply with the diagonal subalgebra in place of $\mathfrak k$. They identify the perfect hull on the free objects with the category of bimodules perfect over the tensor product over $\C[\h]$.

\begin{proof}[Proof of Theorem~\ref{thm:goal}]
The graph in Proposition~\ref{p:graph} gives generation without rotation. The same generation holds with rotation. The component groups do not change, the words have rotation-equivariant lifts, and degree-zero projectors between words lift uniquely by the even spectral sequence of Section~\ref{sec:moment}. Thus a summand cutting out a simple underlying perverse object lifts to its unique equivariant isomorphism class. Truncation and orbit stratification give the constructible category. Cross-block orthogonality from Proposition~\ref{p:rank} extends by rigidity to all words and by the rotation spectral sequence to their equivariant lifts. The category is consequently the direct sum of the $n+1$ perfect hulls.

Apply Lemma~\ref{lem:Morita}, Proposition~\ref{p:algebra} and Proposition~\ref{p:twist}. Without rotation one obtains the equivariant cotangent categories. Since $T^*X=\G\times^K\mathfrak p^*$, descent gives \eqref{eq:aim}. With rotation one obtains the weakly equivariant differential-operator categories, and the preceding descent gives \eqref{eq:aimrot}. The generated spherical action has the Harish-Chandra tensor product of Proposition~\ref{p:spherical}. Reduction of the free model at $\h=0$ agrees with the forgetful functor by Theorem~\ref{thm:formal} and the rotation base change. This completes the proposed proof.
\end{proof}

\section{Verification guide}\label{sec:audit}

\subhead{Logic of the argument}
The computations are arranged so that the comparisons used before formality are statements about the graded Hom spaces. The following dependencies are particularly useful for checking the proof.
\begin{enumerate}[label=(\alph*)]
\item Lemma~\ref{lem:clean} uses finite nilpotent geometry
and the generalized Springer blocks. Proposition~\ref{p:graph}
uses standard and determinant modifications.
The shortcuts in Sections~\ref{sec:graph}--\ref{sec:rank}
use parity and semisimplicity from
\cite[Theorems 32 and 36]{CY}. The weight arguments
give alternate checks on the required objects.
\item The multiplicity-two argument in Proposition~\ref{p:P} uses no assumed Satake equivalence on the relative heart. Its exterior powers are tested for nonvanishing on finite sets of contributing flags. Equation~\eqref{eq:strictwedge} uses naturality at specified prefix points, even on a larger fixed locus. The upper bound for the smaller rank uses only the local quotient computation in Criterion~\ref{thm:rigid}.
\item The quantum relation in Lemma~\ref{lem:quantum} is a consequence of the normal line in \eqref{eq:normal}. The proof of spherical generation in Proposition~\ref{p:spherical} uses the ordinary tensor Satake theorem, Springer flags and equivariant cohomology. It supplies the full algebra of spherical operators in the coordinate used for the relative calculation.
\item For simultaneous formality check the relative shift \eqref{eq:shift9}, the two base changes in \eqref{eq:twochanges}, and the final subcategory in Lemma~\ref{lem:lan}. Section~\ref{subsec:enrich} passes from operations on categories to operations on labeled Hom complexes. Only then is the diagonal weight argument in Section~\ref{subsec:diagonal} applied.
\item The rotation comparison needs the scalar in \eqref{eq:Y} as well as the determinant cover in Proposition~\ref{p:twist}. Lemma~\ref{lem:HC} checks the normalization against the Harish-Chandra eigenvalues of every universal Chern class. The rank-one torus and the balanced normalizer are distinct tests.
\end{enumerate}

\subhead{Tests of Section~\ref{sec:mixed}}
We compared the correction \eqref{eq:shift9} with $2{,}636$ tangent ranks for $1\le n\le6$, including $2{,}164$ cases with negative entries in the list. We counted the free tail coefficients of \eqref{eq:tail} in $165{,}024$ diagonal examples. We also checked the precision bounds on $551{,}856$ choices of levels, types, ranks and parenthesizations with up to six leaves. In $2{,}592$ further examples we changed a lift and a frame in two successive modifications by nondiagonal Laurent matrices and compared the final jet with direct evaluation.

\subhead{Other finite tests}
We checked the common signed endpoint in all $2{,}016$ seed cases with $2\le n\le64$, $r>0$. For two distinct axis weights we checked involutivity and \eqref{eq:flip} symbolically. We tested the braid relation on the six orders of three distinct weights $2,5,11$ with symbolic rotation. In a separate calculation, sparse elimination modulo $1{,}000{,}003$ on derivatives of products of column Vandermondes gives the recursive Springer Betti numbers in every degree for thirteen small partitions. For $(3,3,3)$ the dimensions in increasing polynomial degree are
\[
 1,\ 8,\ 35,\ 103,\ 222,\ 357,\ 414,\ 330,\ 168,\ 42
\]
with sum $1{,}680$. These are consistency checks. They do not determine the sheaf morphisms, the smooth comparison or the higher coherence constraints.
\subhead{Independent arithmetic checks}
A separate calculation starts from the jet codimension to recover all three rows of the table in Section~\ref{sec:graph}. In ranks $1$ through $9$ with output exponents in $[-3,4]$, it gives $19{,}752$ rows, including $1{,}980$ strict inequalities. On the same range the generalized Springer defect equals the length of the reduced word of Remark~\ref{rem:word} for all $24{,}309$ choices of list and signs. For $187$ positive lists in ranks at most six, with exponents at most five, changing the frame by elementary polynomial matrices gives matching polar coefficients in the residue construction and the direct inverse. These tests include repeated parts and both parities of the rank.

\subsection*{Local calculation for the first intermediate component}

Take $n=4$, $r=1$ and $d=2$. This gives a small test of the matrix in Section~\ref{sec:project}, separate from the combinatorial checks. Fix the signs $(+,-)$ on $(-1,0,0,1)$, where the pair of zeroes carries the alternating form. The other sign choice gives the same calculation after tensoring with the sign cover in Section~\ref{sec:rotation}. The rule for the standard representation gives exactly
\[
 (-1,0,0,1)\longrightarrow
 \begin{cases}
 (-1,0,0,3) & \text{by the highest singleton},\\
 (-1,1,1,1) & \text{by the central pair}.
 \end{cases}
\]
The dimensions in \eqref{eq:d} are $4$, $7$ and $5$, respectively. At the second output the inverse fiber with the prescribed input is the conic of isotropic lines in the symmetric three-space. Its dimension is $(3+4-5)/2=1$. Nonisotropic lines at this level give $(-1,-1,1,1)$, which is a different input. The local system on the conic is constant as an ordinary local system.

Let $x$ be the standard character of $S=\C^\times$. The three-space has weights $x,0,-x$. The two fixed points of the conic have opposite tangent weights. Restrict the equivariant classes $1$ and the equivariant hyperplane class to the fixed points. In a choice of order their restrictions are
\[
 (1,1),\qquad (x,-x).
\]
The top class is the one picked out by the second summand. To justify the splitting, before restricting to $S$ retain the connected output stabilizer $\SO_3$. Its classifying space has no degree-two cohomology. Consequently the top generator, up to scaling, has a unique lift in degree two, and projection to it has no degree-two ambiguity from the bottom generator. After localization, in the basis given by the two fixed points and a common parallel trivialization, the projection is
\[
 P_1=\frac{1}{2}
 \begin{pmatrix}1&-1\\-1&1\end{pmatrix}.
\]
Rescaling either coordinate conjugates this matrix by a diagonal matrix. For the critical two-step calculation the common output is $(-1,1,1,3)$. The two fixed orders exchange a paired axis and the highest residual line. Thus the two projections have complementary orders of support, independently of that basis rescaling.

\subsection*{A test of the rotation coordinate}
The matrix test for the rotation coordinate uses $V\otimes L_\lambda$ with $L_\lambda=\wedge^k V$ for $0\le k\le n$ and $L_\lambda=\Sym^k V$ for $0\le k\le4$, in ranks $1$ through $10$. On monomials and wedge basis vectors it constructs $2\Omega+(n-1)\operatorname{id}$ by replacing one index at a time. It checks annihilation by the product of the distinct allowed linear factors with roots $2\lambda_i+n+1-2i$ and checks the trace against Weyl dimensions. There are at most two possible roots in these tests. All $115$ cases and $43{,}459$ matrix columns pass over the integers. This verifies the shift in the representation calculation independently of the geometric duality argument.

We also checked the Casimir differences, sums of dimensions and traces by the Weyl dimension formula for all $3{,}431$ dominant integral weights with entries in $[-3,3]$ in ranks one through seven. This tests the $12{,}012$ allowed one-box branches, including negative weights.

\end{document}